\documentclass[a4paper,11pt]{article}
\usepackage[margin=25mm,a4paper]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,microtype,xcolor}
\definecolor{inkblue}{RGB}{8,43,104}
\usepackage[colorlinks,allcolors=inkblue,bookmarksnumbered=true,unicode]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\pH}{{}^{p}\!\mathcal H}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\pr}{pr}
\hypersetup{pdftitle={Genus bounds and étale covers in the Gopakumar--Vafa theory of local curves},
 pdfauthor={Yexu Xing},pdfsubject={Algebraic geometry},
 pdfkeywords={local curves, Gopakumar--Vafa invariants, genus bounds, Hitchin fibration, étale covers}}
\begin{document}
\begin{center}
{\LARGE Genus bounds and étale covers in the\\[3pt] Gopakumar--Vafa theory of local curves\par}
\vspace{.85em}
{\large Yexu Xing\par}
\end{center}

\begin{abstract}
Let~$C$ be a smooth connected projective complex curve of genus~$g\ge2$ and let~$N$ be a rank-two bundle with~$\det N\simeq K_C$. Write~$[C]$ for the class of the zero section in~$\Tot_C(N)$. In every degree~$r\ge1$, the Maulik--Toda invariants in class~$r[C]$ vanish below genus~$g$. The genus~$g$ invariant is~$(-1)^{h^0(C,N)}\mu(r)r^{2g-3}$, where~$\mu$ is the Möbius function. For~$r>1$ let~$p$ be its least prime divisor. We give a formula through genus~$1+p(g-1)$, where a signed count of connected étale covers of degree~$p$ enters with a factor of~$\mu(r/p)$. In particular, if~$r$ has a square factor and~$r/p$ is square-free, the first nonzero invariant occurs at this genus.

For a fixed support cycle we obtain a lower bound from the multiplicities and the genera of the normalized components. We also prove an upper bound linear in the maximal degree of a line subbundle of~$N$. For~$r>1$, split bundles show that the slope~$\binom r2$ is optimal.
\end{abstract}
\section{The genus range in arbitrary degree}\label{sec:intro}

The prime factors of the covering degree govern the low-genus Gopakumar--Vafa (GV) invariants of a local curve. The multiplicities and genera of individual components give finer constraints. In each degree greater than one, varying the normal bundle alone can make the highest genus arbitrarily large.

\subsection{The lowest genus}

Throughout, $C$ is a smooth connected projective complex curve of genus~$g\ge2$, $K=K_C$ is its canonical bundle and~$N$ is a rank-two bundle with~$\det N\simeq K$. Let~$\tau:X=\Tot_C(N)\to C$ be the projection and let~$[C]$ denote the class of the zero section. We write~$EF=E\otimes F$ for bundles, $H^i(E)=H^i(C,E)$ and~$h^i(E)=\dim_\C H^i(E)$. Put~$u=g-1$ and~$c=h^0(N)$. For~$s\in H^0(N)$ let~$\Gamma_s=s(C)\subset X$.

For a pure one-dimensional sheaf~$\mathcal F$ with compact support on~$X$ put~$r(\mathcal F)=\rk\tau_*\mathcal F$ and~$\chi(\mathcal F)=\sum_{i\ge0}(-1)^i\dim_\C H^i(X,\mathcal F)$. Purity excludes nonzero subsheaves of finite support. Stability for a polarization pulled back from~$C$ means~$\chi(\mathcal G)/r(\mathcal G)<\chi(\mathcal F)/r(\mathcal F)$ for every nonzero proper subsheaf~$\mathcal G$. For each integer~$r\ge1$, let~$\mathcal M_r$ parametrize such stable sheaves of class~$r[C]$ with~$\chi(\mathcal F)=1$. The Hilbert--Chow map
\[
 \pi:(\mathcal M_r)_{\rm red}\longrightarrow\operatorname{Chow}_{r[C]}(X),\qquad
 \mathcal F\longmapsto\sum_Z\operatorname{length}_{\OO_{X,\eta_Z}}(\mathcal F_{\eta_Z})[Z]
\]
sums over the support components~$Z$ with generic points~$\eta_Z$. Its target parametrizes compact effective cycles~$\gamma$ of class~$r[C]$.

We use rational constructible complexes, cohomological shifts~$H^i(\mathcal K[t])=H^{i+t}(\mathcal K)$ and middle perverse cohomology~$\pH^j$. Thus~$\Q_U[\dim U]$ is perverse on a smooth equidimensional~$U$. Write~$\mathcal K_\gamma$ for the derived stalk and~$\chi(\mathcal K)=\sum_{i\in\Z}(-1)^i\dim_\Q\mathbb H^i(\mathcal K)$. For unshifted vanishing cycles~$\phi_f$ we use the perverse normalization~$\phi_f[-1]$. Let~$\varphi_r$ be the vanishing-cycle sheaf for the Calabi--Yau orientation of~\cite[Sections 2.2 and 3]{KK}. On the smooth ambient space~$U$ of the corresponding critical chart~$\{df=0\}$ we use~$\phi_f[-1]\Q_U[\dim U]$, with orientation line~$K_U|_{\{df=0\}_{\rm red}}$.

For a formal variable~$y$ put~$q=-y$ and~$x=2+y+y^{-1}=2-q-q^{-1}$. Following Maulik and Toda~\cite[Lemmas 2.4--2.5 and Definitions 3.7, 3.9]{MT}, define
\begin{equation}\label{intro:gv}
\begin{aligned}
 F_{r,N}(x)&=\sum_{h\ge0}n_{h,r[C]}(X)x^h
             =\sum_{j\in\Z}\chi\big(\pH^j R\pi_*\varphi_r\big)y^j\,,\\
 F_\gamma(x)&=\sum_{h\ge0}n^{\rm loc}_{h,\gamma}x^h
             =\sum_{j\in\Z}\chi\big((\pH^j R\pi_*\varphi_r)_\gamma\big)y^j\,.
\end{aligned}
\end{equation}
Here~$h$ is the GV genus. We write~$[x^h]F$ for the coefficient of~$x^h$ and take degrees in~$x$, with~$\deg 0=-\infty$. With~$\chi_c$ denoting compactly supported Euler characteristic, Euler integration of a constructible function~$\psi$ and the local-to-global formula~\cite[(2.10)]{MT} read
\[
 \int_S\psi\,d\chi=\sum_{v\in\psi(S)}v\,\chi_c(\psi^{-1}(v)\cap S),\qquad
 F_{r,N}=\int_{\operatorname{Chow}_{r[C]}(X)}F_\gamma\,d\chi(\gamma)\,.
\]
On complex algebraic constructible sets~$\chi_c=\chi$. The Möbius function is~$\mu(r)=0$ if a prime square divides~$r$ and~$\mu(r)=(-1)^j$ for a product of~$j$ distinct primes, including~$\mu(1)=1$.

\begin{theorem}[Möbius law]\label{thm:mobius}
For every~$r\ge1$, both~$F_{r,N}$ and~$F_\gamma$ are divisible by~$x^g$. Their coefficients at genus~$g$ are
\begin{equation}\label{local:lowest}
 n_{g,r[C]}(X)=(-1)^c\mu(r)r^{2g-3},\qquad
 n^{\rm loc}_{g,\gamma}=
 \begin{cases}
 n_{g,r[C]}(X)&\text{if }\gamma=r[\Gamma_s]\text{ for some }s,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
For every~$s\in H^0(C,N)$ one has~$F_{r[\Gamma_s]}=F_{r,N}$ in all genera.
\end{theorem}

In particular, if a prime square divides~$r$, the genus~$g$ contribution vanishes separately at every cycle. Section~\ref{sec:comparison} proves the theorem by identifying~$\mu(r)r^{2g-3}$ with a character variety Euler characteristic~\cite[Corollary 1.1.1]{HRV}.

\paragraph{Euler characteristic.}
All numerical GV formulas also hold for every sheaf Euler characteristic~$e'\in\Z$ in the generalized semistable theory. For the good moduli map~$\rho$ from the stack of semistable sheaves (weak slope inequality), the sheaf replacing~$\varphi_r$ is~$\pH^1R\rho_*\varphi_{\rm stack}$, with~$\varphi_{\rm stack}$ the oriented vanishing-cycle sheaf~\cite[(2.6)--(2.7)]{KK}. The independence of~$e'$ is due to Kinjo and Koseki, globally by~\cite[Theorem~1.7]{KK} and at each cycle by~\cite[Definition~2.8, Remark~2.11 and Theorem~3.1]{KK}. We work throughout with~$e'=1$.

\subsection{The first range and its boundary}

For~$r>1$ let~$p$ be its least prime divisor and set~$m=r/p$. For each integer~$j\ge1$ let~$\mathcal E_j$ be the set of isomorphism classes over~$C$ of connected finite étale covers of degree~$j$. Each has genus~$G_j=1+ju$. For such a cover~$f:C'\to C$ write
\begin{equation*}
 V_f=\ker\big(\tr_f:f_*\OO_{C'}\to\OO_C\big),\qquad
 A_j(C,N)=\sum_{[f]\in\mathcal E_j}\frac{(-1)^{h^0(C,N\otimes V_f)}}{|\Aut_C(f)|}\,.
\end{equation*}
Here~$\tr_f$ is the algebra trace and~$\Aut_C(f)$ the deck group. Put~$A_j(C)=\sum_{[f]\in\mathcal E_j}1/|\Aut_C(f)|$. Inversion symmetry defines~$P_j\in\Z[x]$ by~$P_j(2-q-q^{-1})=2-q^j-q^{-j}$. In particular, $P_j(x)=j^2x+O(x^2)$.
 Stability of a bundle~$E$ means~$\deg E'/\rk E'<\deg E/\rk E$ for all proper nonzero subbundles~$E'$, with~$\le$ for semistability. A general stable~$N$ lies in a nonempty Zariski open of the stable moduli for fixed~$C$ and determinant~$K$.

\begin{theorem}[First range]\label{thm:prime}
For every~$r>1$ and every~$N$ as above, in~$\Q[x]$ we have
\begin{equation}\label{intro:prime}
 (-1)^c F_{r,N}(x)\equiv
 \frac{\mu(r)}{r}\,xP_r(x)^u+
 \mu(m)m^{2G_p-3}A_p(C,N)x^{G_p}\pmod{x^{G_p+1}}\,.
\end{equation}
For~$p\in\{2,3,5\}$ and general stable~$N$, one has~$c=0$ and every sign in~$A_p(C,N)$ is positive.
\end{theorem}

The two terms of~\eqref{intro:prime} may be fractional at the boundary. For~$p>5$ we retain the signs even for general~$N$.

\begin{corollary}\label{cor:shape}
Let~$r>1$ and write~$n_h=n_{h,r[C]}(X)$. For square-free~$r$, every~$n_h$ with~$g\le h<G_p$ is nonzero, of sign~$(-1)^{c+h-g}\mu(r)$. The absolute values are strictly log-concave, so $|n_h|^2>|n_{h-1}n_{h+1}|$ whenever all three indices lie in this interval. For arbitrary~$r>1$ with~$g+1<G_p$,
\begin{equation*}
 n_{g+1}=-\frac{(g-1)(r^2-1)}{12}\,n_g\,.
\end{equation*}
If~$r$ has a square factor but~$m$ is square-free, the first nonzero genus is exactly~$G_p$ for every~$N$. The exponent of~$p$ in~$n_{G_p}$ is~$2G_p-4$. If~$m$ has a square factor, all coefficients through~$G_p$ vanish.
\end{corollary}

\paragraph{Degrees four and eight.}
For~$r=4$ we have~$\mu(r)=0$ but~$\mu(m)=-1$. Connected double covers correspond to the~$4^g-1$ nontrivial two-torsion lines and have two automorphisms each. For general stable~$N$ the first nonzero coefficient is~$n_{2g-1,4[C]}(X)=-2^{4g-6}(4^g-1)$. For~$g=2$ this gives~$-60$, as in~\cite[Table~2]{BPstates}. Example~\ref{ex:twotorsion} gives~$-52$ for a stable bundle with the same~$h^0(C,N)=0$. In degree eight both Möbius factors vanish, so every coefficient through~$2g-1$ is zero for every~$N$.

\subsection{Individual cycles and the upper end}

Write an effective compact cycle as~$\gamma=\sum_{i=1}^{b_\gamma}m_i[Z_i]$, with distinct integral curves~$Z_i$ and positive multiplicities. Write~$g_i$ for the genus of the normalization of~$Z_i$ and~$r_i$ for its degree over~$C$. Then~$r=\sum_{i=1}^{b_\gamma}m_i r_i$. Put
\begin{equation*}
 M=\gcd_i m_i,\qquad \nu=r/M,\qquad
 H_\gamma=b_\gamma+\sum_i\frac{m_i}{M}(g_i-1).
\end{equation*}
If~$\nu=1$ then~$\gamma$ is a multiple of a graph and Theorem~\ref{thm:mobius} applies.

\begin{theorem}[Normalization bound]\label{local:mobius}
For~$\nu>1$ one has~$x^{H_\gamma}\mid F_\gamma$ and~$H_\gamma\ge G_\nu+b_\gamma-1$. In genus~$G_\nu$ the coefficient vanishes unless~$\gamma=M[Z]$ and the normalization of~$Z$ induces a connected étale cover~$f:C'\to C$ of degree~$\nu$. In that case
\begin{equation}\label{local:cover}
 n^{\rm loc}_{G_\nu,\gamma}=(-1)^{h^0(C',f^*N)}\mu(M)M^{2G_\nu-3}\,.
\end{equation}
\end{theorem}

In particular this applies to composite~$\nu$. For example, two distinct graphs of multiplicities three and four give~$H_\gamma=2+7(g-1)$, although the sum of their genera is only~$2g$. Since~$\nu\mid r$, a cycle other than a multiple of a graph can contribute at~$G_p$ only for~$\nu=p$. Together with Theorem~\ref{thm:mobius} this makes both square-factor vanishings above valid at each cycle. Section~\ref{sec:prime} proves Theorems~\ref{thm:prime} and~\ref{local:mobius} and Corollary~\ref{cor:shape}.

\begin{theorem}[Upper bound]\label{thm:upper}
Let~$r\ge2$ and~$\alpha(N)=\max\{\deg A\mid A\subset N\text{ a line subbundle}\}$. Then
\begin{equation}\label{eq:upper}
 \max\{\deg F_{r,N},\deg F_\gamma\}\le
 1+ru+\binom r2\alpha(N)+g(r-1)(r-2).
\end{equation}
If~$N=A\oplus KA^{-1}$ for a line bundle~$A$ with~$\ell_A=\deg A>2g-2$, put~$d_A=1+ru+\binom r2\ell_A$ and~$b_A=\binom{r+1}{2}\ell_A-ru$. Then for every~$\gamma$,
\begin{equation}\label{eq:positive}
 \deg F_{r,N}=\deg F_\gamma=d_A,\qquad
 [x^{d_A}]F_{r,N}=[x^{d_A}]F_\gamma=(-1)^{b_A}.
\end{equation}
\end{theorem}

Thus for fixed~$g,r$ with~$r>1$ the slope of the bound in~$\alpha(N)$ is optimal. For semistable~$N$ we may replace~$\alpha(N)$ by~$g-1$. The proof is in Section~\ref{sec:upper}.

\subsection{Relation to earlier work and method}

Bryan and Pandharipande defined idealized local Bogomolny--Prasad--Sommerfield (BPS) numbers by multiple-cover inversion of local Gromov--Witten integrals~\cite[Definitions 1.7--1.8]{BPstates}. Their genus index~$j$ corresponds to~$h=g+j$ here. Their étale contribution in our grading is
\begin{equation}\label{intro:bp}
 x\sum_{k\mid r}\frac{\mu(k)}{k}\,A_{r/k}(C) P_k(x)^{(r/k)u}\,.
\end{equation}
We use~$\mu(k)/k$ as in~\cite[(4) and the penultimate display on p.~300]{BPstates}. For their Gromov--Witten variable~$\lambda$ we set~$q=\exp(\sqrt{-1}\lambda)$, so~$x=4\sin^2(\lambda/2)$. Multiplying by~$x$ shifts the exponent from~$h-1$ to~$h$. By~\cite[Lemma 1.11]{BPstates} the étale contribution gives their full local numbers through~$G_p$, since the divisor in that lemma is at least~$p$. Only~$r/k=1,p$ can enter this range. As~$A_1(C)=1$, expansion of~\eqref{intro:bp} gives precisely the unsigned right side of~\eqref{intro:prime}. This proves agreement in the stated range for general stable~$N$ when~$p=2,3,5$. Our calculation uses the sheaf definition throughout and requires no rigidity hypothesis on~$C\subset X$.

In degree two Davison and Koseki~\cite[Theorems 1.2--1.3]{DK} computed the genus-two polynomial and extremal terms in arbitrary base genus for general extensions. The full degree-two formula for general extensions on each fixed curve and the sign of the lowest term for special extensions appear in~\cite[Theorem 1, Corollary 2 and (6.2)]{Xing}. Here the sign attached to a cover also records the dependence on~$N$ at the first boundary.

\paragraph{Proof strategy.}
We present~$N$ and~$\OO_C\oplus K$ with the same positive quotient. After removing the scalar sign, we compare two linear functions on the same trace-free Hitchin base. The split case links the calculation to character varieties by identifying the perverse and weight filtrations, as anticipated in~\cite[Section 4]{CDP}. A constant part of the cohomology of nearby smooth spectral curves gives a factor of~$x$ for each unit of genus on the normalizations. This determines the lowest term. For~$\OO_C\oplus K$, Proposition~\ref{prop:splitends} gives the first nonzero genus~$1+(r/\operatorname{rad}(r))u$, where~$\operatorname{rad}(r)$ is the product of the distinct prime factors of~$r$, and the last genus~$1+r^2u$.

A reducible spectral curve can have small normalization genus even for large~$p$. A meromorphic projector rules out contributions supported only on such factorizations and, in prime degree, reduces the full polynomial to Euler integrals of Hilbert scheme data on integral curves (Proposition~\ref{prop:reconstruct}). At the boundary, cyclic covers separate the branches of a curve of multiplicity~$m$, reducing the calculation to rank~$m$ on its normalization. This gives the factor~$\mu(m)$. The linear function restricts to a quadratic form on each space of covering sections. Its radical determines the signs. For the upper bound we vary the spectral equation through a finite subscheme whose length is controlled by~$\alpha(N)$.
\section{The lowest coefficient and the split case}\label{sec:comparison}

The extension class of a bundle enters the calculation through a quadratic form on the scalar field and a linear function on the trace-free Hitchin base. We first separate these two contributions, then compute the split reference polynomial.

\subsection{A common Hitchin system}

Fix~$r>1$. For any finite list of bundles~$N$ as in Section~\ref{sec:intro} choose a line bundle~$L$ of degree~$\ell$ sufficiently large for all the comparisons of~\cite[Lemmas 3.3--3.4]{KK}. We take~$\ell>2g-2$ and may increase it at any step. Each~$N^\vee L$ is then globally generated. Vanishing at a specified point imposes two conditions, so a general homomorphism~$N\to L$ is surjective. Write
\begin{equation}\label{comparison:extension}
 0\longrightarrow KL^{-1}\longrightarrow N\longrightarrow L\longrightarrow 0,
 \qquad e\in\Ext^1(L,KL^{-1})\simeq H^0(L^2)^\vee
\end{equation}
for a presentation and its class under Serre duality. On~$V=H^0(L)$, of dimension~$k=\ell-u$, the connecting map is the symmetric form~$(s,t)\mapsto e(st)$. Its radical is the image of~$H^0(C,N)$ and has dimension~$c$, since~$\deg(KL^{-1})<0$.

If~$\mathcal F\in\mathcal M_r$, then~$\deg(\tau_*\mathcal F)=ru+1$. Fix~$D\in\Pic^{-u}(C)$ and replace~$\mathcal F$ by~$\mathcal F\otimes\tau^*D$. This preserves cycles and stability and gives~$\deg E=1$ and~$\chi(E)=1-ru$ for~$E=(\tau_*\mathcal F)\otimes D$. Let~$M^0$ parametrize stable pairs~$(E,\Psi)$ with~$\rk E=r$, $\deg E=1$ and a traceless field~$\Psi:E\to E\otimes L$. The determinant varies. Higgs stability tests the slope inequality only on subbundles~$E'$ with~$\Psi(E')\subset E'\otimes L$. Set
\begin{equation*}
 B=\bigoplus_{i=2}^r H^0(L^i),\qquad b=\dim B,\qquad
 d=1+ru+\binom r2\ell,\qquad b+d=(r^2-1)\ell+g\,.
\end{equation*}
Let~$v$ be the tautological section on~$\Tot_C(L)$. For~$a=(a_2,\ldots,a_r)\in B$ the spectral curve~$Y_a$ has equation~$\mathsf F_a(v)=v^r+\sum_{i=2}^ra_i v^{r-i}=0$. The Hitchin map~$h_L:M^0\to B$ sends~$(E,\Psi)$ to the unique~$a$ with~$\det(v\id-\Psi)=\mathsf F_a(v)$. We take the scheme structure even for repeated factors. The direct image of~$\OO_{Y_a}$ on~$C$ is~$\bigoplus_{i=0}^{r-1}L^{-i}$, so~$d=1-\chi(\OO_{Y_a})$. The moduli space is smooth of dimension~$b+d$ and~$h_L$ is proper. We use the positive-twist coprime Hitchin system of~\cite[Sections 2 and 9]{CL}. For any $L$-valued field~$\Phi$ put~$\sigma=\tr(\Phi)/r$ and~$\Psi=\Phi-\sigma\id$. In coordinates~$(\sigma,a)$ the full map is~$\id_V\times h_L:V\times M^0\to V\times B$. Put~$w:B\to\C$, $w(a)=-e(a_2)$. For~$j\in\Z$ and~$a\in B$ put
\begin{equation}\label{comparison:stalk}
 \mathcal P_j=\pH^j R(h_L)_*\Q_{M^0}[b+d],\quad
 D_a(x)=\sum_{j\in\Z}\chi((\mathcal P_j)_a)y^j,\quad
 J_e=\int_{\{w=1\}}D_a\,d\chi\,.
\end{equation}
Relative hard Lefschetz makes~$D_a$ symmetric in~$y,y^{-1}$, hence a polynomial in~$x$.

\subsection{From the critical chart to individual cycles}

We first check that projection to~$L$ retains the information needed to distinguish Chow cycles. Every compact curve in~$X$ is finite over~$C$, since the fibres of~$X\to C$ are affine. For~$\gamma=\sum_i m_i[Z_i]$ let~$f_i:\widetilde Z_i\to C$ be the induced covers. The maps to~$X$ define sections~$t_i\in H^0(\widetilde Z_i,f_i^*N)$. The power sums are~$S_j(\gamma)=\sum_i m_i\tr_{f_i}(t_i^j)\in H^0(\Sym^jN)$ for~$1\le j\le r$. At the generic point, Newton's identities recover the characteristic polynomial of a formal linear combination of the two fibre coordinates. Factoring it recovers their joint values with multiplicity. For~$\ell$ large the kernels
\begin{equation*}
 \ker(\Sym^iN\longrightarrow L^i)=KL^{-1}\otimes\Sym^{i-1}N,\qquad 1\le i\le r\,,
\end{equation*}
have no sections. Projection is therefore injective on these power sums. The finite map on the Chow image in~\cite[Remark 2.15, (3.9) and Lemma 3.9]{KK} preserves perverse degrees and separates the stalks.

Subtract the mean~$S_1(\gamma)/r$ from every sheet and project to~$L$. Write~$a\in B$ for the coefficients of the resulting monic polynomial. Then~$a=0$ exactly when~$\gamma$ is a multiple of a graph. Also~$w(a)=0$. In fact~$-2a_2$ lifts to the centred second power sum in~$H^0(\Sym^2N)$ and hence to~$H^0(N\otimes L)$ by symmetrization and projection on one factor. The connecting map of~\eqref{comparison:extension} tensored by~$L$ is~$e$.

\begin{lemma}\label{comparison:conic}
On~$\A^n$ let~$t\in\C^\times$ act by~$z_i\mapsto t^{w_i}z_i$ for integers~$w_i>0$, $1\le i\le n$. Suppose~$f:\A^n\to\C$ satisfies~$f(t\cdot z)=t^D f(z)$ for an integer~$D>0$. For an equivariant constructible complex~$\mathcal F$,
\begin{equation*}
 \chi(\phi_f[-1]\mathcal F)=\chi(\mathcal F_0)
      -\int_{\{f=1\}}\chi(\mathcal F_a)\,d\chi(a)\,.
\end{equation*}
\end{lemma}
\begin{proof}
Contraction computes the global Euler number of an equivariant complex by its stalk at zero. Apply this also to the vanishing cycles, which are conic for positive real scaling. Put~$d_w=\operatorname{lcm}(w_1,\ldots,w_n)$. Under rescaling from a small positive level to level one, a neighbourhood given by~$\sum_i|z_i|^{2d_w/w_i}\le\epsilon$ expands to exhaust the latter level. A stratified semialgebraic trivialization at infinity gives the stabilized Euler number. This is the contraction and nearby-fibre argument of~\cite[Lemmas 2.11--2.12]{DK}. The shift in the statement gives the indicated order of subtraction.
\end{proof}

For~$a\in w^{-1}(0)$ use the local Milnor fibre~$M_a=\overline{\mathbb B}_\epsilon(a)\cap w^{-1}(\eta)$ in a closed ball, with~$0<|\eta|\ll\epsilon\ll1$. For the point~$a$ attached to~$\gamma$ we claim
\begin{align}
 (-1)^c F_\gamma &=D_a-\int_{M_a}D_z\,d\chi(z)\,,\label{local:milnor}\\
 (-1)^c F_{r,N}&=D_0-J_e\,.\label{comparison:chart}
\end{align}
By the critical chart of Kinjo--Masuda~\cite[Theorem 5.6 and Proposition 5.7]{KM} and the oriented comparison of Kinjo--Koseki~\cite[Propositions 3.6, 3.8, 3.10 and (3.13)]{KK}, the potential on the smooth Higgs moduli is
\begin{equation*}
 e\big(\tr((\sigma\id+\Psi)^2)/2\big)=\tfrac r2 e(\sigma^2)+w(a)\,.
\end{equation*}
The projection of the mean lies in the scalar radical. On this radical the normalized vanishing cycles of the first summand have stalk Euler number~$(-1)^c$, since the transverse Morse group has rank one in degree zero. Apply Thom--Sebastiani and proper pushforward to the second summand. The functor~$\phi_w[-1]$ is perverse exact and its stalk Euler function is the original function minus the integral over the Milnor fibre~\cite[Corollary 4.14, Proposition 4.19 and Remark 4.23]{MaxSch}. Applying it to each~$\mathcal P_j$ proves~\eqref{local:milnor}. For the global calculation the scalar radical has Euler number one. On~$B$ apply Lemma~\ref{comparison:conic} with weights~$2,\ldots,r$ to get~\eqref{comparison:chart}. If~$w=0$, both nearby terms are empty. At~$a=0$ the two formulas agree by the same rescaling, proving~$F_{r[\Gamma_s]}=F_{r,N}$ for all~$s\in H^0(N)$.

\subsection{A factor from the normalizations}

\begin{proposition}\label{comparison:div}
Suppose~$[Y_a]=\sum_i m_i[Y_i]$ with distinct integral components~$Y_i$ and normalizations~$\widetilde Y_i$. Put~$s=\sum_i g(\widetilde Y_i)$ and~$B_a(t)=\sum_{i\ge0}\dim H^i(h_L^{-1}(a),\Q)t^i$. Then
\begin{equation}\label{comparison:betti}
 D_a\in x^s\Z[x],\qquad
 [x^s]D_a=(-1)^{b+d+s}\left.\frac{B_a(t)}{(1+t)^{2s}}\right|_{t=-1}\,.
\end{equation}
The division on the right is polynomial, even for a nonreduced spectral curve.
\end{proposition}
\begin{proof}
On~$B^{\rm sm}=\{a\in B\mid Y_a\text{ is smooth}\}$ let~$\mathcal H$ be the local system with fibres~$H^1(Y_a,\Q)$. For the inclusion~$\iota:B^{\rm sm}\hookrightarrow B$ write~$\IC_B(\mathcal L)=\iota_{!*}(\mathcal L[b])$ for perverse intermediate extension. For~$a\in B^{\rm sm}$ the fibre~$h_L^{-1}(a)$ is a torsor under~$\Pic^0(Y_a)$. The support theorem of Chaudouard--Laumon~\cite[Théorème 9.1 and addendum]{CL}, for~$\ell>2g-2$ and degree coprime to rank, gives
\begin{equation*}
            \mathcal P_j=\IC_B(\wedge^{d+j}\mathcal H),\qquad -d\le j\le d\,,
\end{equation*}
with all other terms zero. Here we use the Betti form of the support theorem. Comparison over~$\C$ and extension of scalars to an adic coefficient field preserve the direct image and intermediate extension, and scalar extension is faithful. Removing the smooth scalar factor from both source and base gives the displayed trace-free formula.

Take a regular neighbourhood of the reduced spectral curve in~$\Tot_C(L)$, obtained by compatible triangulation in a projective completion. It retracts onto the reduced curve. By the normalization sequence its first cohomology surjects onto~$\bigoplus_i H^1(\widetilde Y_i,\Q)$. Choose lifts of a basis and let~$U$ be their span. By properness the spectral curves over a small ball about~$a$ lie in the neighbourhood. Restriction gives flat sections on the smooth part of the ball. Write~$\alpha_i,\beta_i$ for the pullbacks of~$\alpha,\beta\in U$ to~$\widetilde Y_i$. On a nearby smooth curve~$Y_t$ the cup pairing is
\begin{equation*}
       \int_{Y_t}\alpha\beta=\sum_i m_i\int_{\widetilde Y_i}\alpha_i\beta_i\,.
\end{equation*}
Indeed, over a small disc around a general point of~$C$ take disjoint tubes around the distinct sheets. A compactly supported two-form of integral one in the disc, pulled back on one tube and extended by zero on the remaining neighbourhood, tests that sheet. Taking one sheet per component gives a basis of second cohomology by normalization. On a nearby curve integration over the chosen tube counts exactly~$m_i$ roots with multiplicity. This proves the formula and the nondegeneracy of the pairing on~$U$.

Thus locally~$\mathcal H=\underline U\oplus\mathcal W$ with~$\mathcal W=\underline U^\perp$. For~$0\le j\le 2d-2s$ and~$z\in\Z$ put~$c_{j,z}=\dim H^z(\IC(\wedge^j\mathcal W)_a)$. Additivity and locality of intermediate extension give
\begin{align*}
 D_a&=y^{-d}(1+y)^{2s}\sum_{j,z}(-1)^z c_{j,z}y^j,\\
 B_a(t)&=(1+t)^{2s}\sum_{j,z}c_{j,z}t^{b+j+z}.
\end{align*}
The second equality uses the decomposition theorem and proper base change. The constant exterior factor of degree~$i$ occurs in perverse index~$i+j-d$, hence in ordinary degree~$b+i+j+z$. Dividing the first line by~$x^s$ leaves a symmetric Laurent polynomial. Setting~$y=-1$ in that quotient proves~\eqref{comparison:betti}.
\end{proof}

\subsection{The split reference value}

Take~$N_0=\OO_C\oplus K$ and write~$e_0$ for the class of a presentation with the same quotient~$L$. Since~$h^0(N_0)=g+1$, subtracting~\eqref{comparison:chart} for the two bundles gives
\begin{equation}\label{comparison:split}
 (-1)^c F_{r,N}=(-1)^{g+1}F_{r,N_0}+J_{e_0}-J_e\,.
\end{equation}

For~$N_0$ a sheaf corresponds to a~$K$-valued Higgs bundle with a commuting endomorphism~\cite[Lemma 2.12]{KK}. The Higgs bundle is stable, since a first destabilizing term would be preserved by the endomorphism and the degree is coprime to the rank. Simplicity makes the endomorphism scalar. This gives the product of the canonical Higgs moduli with~$\A^1$, including in families. The scalar and the canonical power sums embed the product base as a closed subspace of the joint base, since mixed power sums are determined by them. The symplectic structure on the canonical moduli trivializes its canonical bundle. We may use the smooth orientation and the shifted constant sheaf by numerical independence of Calabi--Yau orientation~\cite[Remark 2.9(1), Propositions 5.8 and 5.12, Example 5.18]{KK}.

Let~$M_{\rm Dol}$ be the moduli space of stable~$K$-valued Higgs bundles of rank~$r$ and degree one. For~$\zeta=\exp(2\pi\sqrt{-1}/r)$ take the twisted character variety modulo simultaneous conjugation~\cite[Section 2.2]{HRV}
\[
 M_B=\Big\{(A_i,B_i)_{i=1}^g\in\GL_r(\C)^{2g}\ \Big|
 \prod_{i=1}^g A_iB_iA_i^{-1}B_i^{-1}=\zeta I_r\Big\}\big/\!\big/\GL_r(\C)\,.
\]
Both spaces have dimension~$2\delta$, where~$\delta=1+r^2u$. For a variety~$Z$ put
\begin{equation*}
 E(Z,q)=\sum_{i,v\in\Z}(-1)^i q^{v/2}\dim\Gr^W_v H^i_c(Z,\Q),\qquad E_r(q)=E(M_B,q)\,,
\end{equation*}
where~$W$ is the weight filtration and~$\Gr^W_v=W_v/W_{v-1}$. Write~$\mathsf P$ for the perverse filtration of the full canonical Hitchin map~$h_K$. For~$i,a\in\Z$ we use~$j=a-\delta$ and~$\Gr^{\mathsf P}_a H^i(M_{\rm Dol})\simeq\mathbb H^{i-2\delta-j}(\pH^jR(h_K)_*\Q[2\delta])$. The scalar line contributes~$-1$. With~$q=-y$ we obtain
\begin{equation}\label{comparison:weight}
 F_{r,N_0}=-q^{-\delta}\sum_{i,a}(-1)^i q^a
          \dim\Gr^{\mathsf P}_a H^i(M_{\rm Dol},\Q)=-q^{-\delta}E_r(q)\,.
\end{equation}
Indeed, we have~$\mathsf P_a H^i(M_{\rm Dol})=W_{2a}H^i(M_B)=W_{2a+1}H^i(M_B)$ under nonabelian Hodge theory~\cite[Theorem 0.2]{MS}. Smooth duality converts the ordinary weight polynomial into~$q^{2\delta}E_r(q^{-1})$, equal to~$E_r(q)$ by~\cite[Theorem 3.5.1 and Corollary 3.5.3]{HRV}.

The associated twisted~$\mathrm{PGL}_r$ character variety~$\widetilde M_B$ is the quotient of~$M_B$ by~$(\C^\times)^{2g}$ acting by independent scalar multiplication of the matrices. By~\cite[(2.2.11) and Section 3.7]{HRV}, $E_r(q)=(q-1)^{2g}E(\widetilde M_B,q)$. Since~$x=-(q-1)^2/q$, this gives
\begin{equation}\label{comparison:pgl}
 (-1)^{g+1}F_{r,N_0}(x)=x^g q^{g-\delta}E(\widetilde M_B,q)\,.
\end{equation}

\begin{corollary}\label{comparison:origin}
In rank one take~$B=\{0\}$, $b=0$, $d=g$ and~$h_L:\Pic^1(C)\to B$. For every rank~$r\ge1$ and sufficiently positive twist,
\begin{equation*}
                   [x^g]D_0=\mu(r)r^{2g-3}\,.
\end{equation*}
\end{corollary}
\begin{proof}
Away from the origin, a single reduced component must have degree at least two over~$C$, since a repeated graph of trace zero is the zero section. Riemann--Hurwitz and Proposition~\ref{comparison:div} therefore give divisibility by~$x^{2g-1}$ away from zero, also for several components. Hence~$J_{e_0}$ has zero coefficient at~$g$. By~\eqref{comparison:chart} for~$N_0$ it remains to divide~\eqref{comparison:pgl} by~$x^g$ and set~$q=1$. This gives~$\chi(\widetilde M_B)=\mu(r)r^{2g-3}$ by~\cite[Corollary 1.1.1]{HRV}. In rank one the same origin formula follows directly from the Jacobian.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mobius}]
For~$r=1$ the cycle is a graph. Before the degree shift by~$D$, the line has degree~$g$. A rank-one Higgs field with values in~$N$ is a section of~$N$, so the Hilbert--Chow map is projection from~$\Pic^g(C)\times H^0(C,N)$ to the second factor. The Picard variety contributes~$y^{-g}(1+y)^{2g}=x^g$ and the base contributes~$(-1)^c$ both locally and globally.

Suppose~$r>1$. Proposition~\ref{comparison:div} gives~$x^g\mid D_0$. Off the origin we have~$x^{2g-1}\mid D_a$ as in the proof of Corollary~\ref{comparison:origin}. The nearby fibres in~\eqref{local:milnor} avoid zero, so their integrals have the same divisibility. The origin value in Corollary~\ref{comparison:origin} now gives both assertions by~\eqref{local:milnor} and~\eqref{comparison:chart}.
\end{proof}
\subsection{The full split polynomial}\label{sec:fullsplit}

We compute both ends of~$F_{r,N_0}$ using the unsigned cover counts~$A_a(C)$. Throughout this subsection~$T$ is formal, $[T^a]$ extracts its coefficient of degree~$a$ and~$\log(1+z)=\sum_{j\ge1}(-1)^{j-1}z^j/j$ is the ordinary formal logarithm. For a partition~$\lambda=(\lambda_1\ge\lambda_2\ge\cdots)$ of~$|\lambda|=\sum_{i\ge1}\lambda_i$ let~$\lambda'$ denote the transpose and~$h_\square$ the hook length of a box, one plus the numbers of boxes to its right and below. For~$i\ge0$ put
\begin{equation*}
 z_i=\sum_{\lambda\vdash i}\bigg(\prod_{\square\in\lambda}h_\square\bigg)^{2u},\qquad z_0=1\,.
\end{equation*}

\begin{lemma}\label{prime:mass}
For every~$a\ge1$ we have~$A_a(C)=[T^a]\log\sum_{i=0}^a z_i T^i$.
\end{lemma}
\begin{proof}
For a finite group~$G$ let~$Z=\sum_{s,t\in G}sts^{-1}t^{-1}\in\C[G]$. By Schur averaging and character orthogonality, $Z$ acts on each irreducible complex representation~$\rho$ by~$|G|^2/(\dim\rho)^2$. The identity coefficient of~$Z^g$ counts surface group homomorphisms. The regular trace thus gives
\[
 \frac{\#\Hom(\pi_1(C),G)}{|G|}
 =\frac{\tr_{\rm reg}(Z^g)}{|G|^2}
 =\sum_{[\rho]}\left(\frac{|G|}{\dim\rho}\right)^{2u},
\]
summing over irreducible classes. For the symmetric group on~$i$ letters this is~$z_i$ by the hook-length formula~\cite{Hook}. By the equivalence of finite topological and finite étale covers~\cite[Exp.~XII, Théorème 5.1]{SGA1}, it is the weighted count of all degree~$i$ covers. A multiset with~$j$ equal connected components has an extra automorphism factor~$j!$ for those components. Taking the logarithm extracts the connected covers, as in~\cite[Lemma C2]{BPstates}.
\end{proof}

For~$a\ge1$ put
\begin{equation*}
 H_\lambda(q)=q^{-\sum_i(\lambda'_i)^2/2}\prod_{\square\in\lambda}(1-q^{h_\square}),
 \qquad L_a(q)=[T^a]\log\sum_\lambda H_\lambda(q)^{2u}T^{|\lambda|}\,.
\end{equation*}
The empty partition contributes one. In~\cite[(2.4.7), (3.5.3)--(3.5.11)]{HRV} one has~$U_a(q)=aL_a(q)$ and~$V_r(q)=q^{1-\delta}E_r(q)/(q-1)^2$. Hence~$F_{r,N_0}=xV_r(q)$ by~\eqref{comparison:weight}, and Möbius inversion in~\cite[(3.5.11)]{HRV} gives
\begin{equation}\label{prime:hooks}
 F_{r,N_0}=x\sum_{j\mid r}\frac{\mu(j)}{j}L_{r/j}(q^j)\,.
\end{equation}
Transposition of partitions makes~$L_a(q^j)$ invariant under inversion. Every product of total size~$a$ in the logarithm vanishes to order at least~$2ua$ at~$q=1$. For a divisor~$j\mid r$ with~$a=r/j$, each hook length~$h$ contributes~$(-1)^u(jh)^{2u}x^u$ to leading order after taking the power~$2u$, since~$x=-(q-1)^2/q$. Hence Lemma~\ref{prime:mass} gives
\begin{equation}\label{eq:hook-leading}
 \frac{x}{j}L_a(q^j)=(-1)^{au}j^{2au-1}A_a(C)x^{1+au}+O(x^{2+au})\,.
\end{equation}

\begin{proposition}\label{prop:splitends}
Let~$r\ge2$, $R=\operatorname{rad}(r)$, $a=r/R$ and~$H=G_a$. The smallest and largest genera with nonzero invariants on~$N_0$ are~$H$ and~$\delta=1+r^2u$. Writing~$F=F_{r,N_0}$, we have
\begin{equation*}
 [x^H]F=(-1)^{au}\mu(R)R^{2H-3}A_a(C),\qquad
 [x^\delta]F=(-1)^{ru},\qquad
 [x^{\delta-1}]F=-2u(r^2-1)(-1)^{ru}.
\end{equation*}
\end{proposition}
\begin{proof}
The largest divisor with nonzero Möbius function is~$R$, so~\eqref{eq:hook-leading} gives the unique lowest term. The count~$A_a(C)$ is positive since cyclic covers exist. At infinity the hook formula gives
\begin{equation*}
 H_\lambda(q)^{2u}=q^{u\sum_i\lambda_i^2}
                    \prod_{\square\in\lambda}(1-q^{-h_\square})^{2u}
\end{equation*}
by summing the hook lengths. Among size~$r$ products in the logarithm, only the single row~$(r)$ has exponent~$ur^2$. All other lists of row lengths have sum of squares at most~$(r-1)^2+1$, and terms with~$j>1$ have exponent at most~$ur^2/j$. Thus only that row contributes to the first two powers at infinity. It has one hook of length one, so~$F=-q^\delta+(2u+2)q^{\delta-1}+O(q^{\delta-2})$. Use~$x=-q(1-q^{-1})^2$ to conclude.
\end{proof}

For the global comparison we need the entire range through~$G_p$. Only~$r/j=1,p$ enter, and~$L_1(q^r)=(-P_r(x))^u$. Hence
\begin{equation}\label{eq:split-range}
 (-1)^{g+1}F_{r,N_0}\equiv
 \frac{\mu(r)}r xP_r(x)^u+
 (-1)^{(p-1)u}\mu(m)m^{2G_p-3} A_p(C)x^{G_p}
 \pmod{x^{G_p+1}}\,.
\end{equation}
\section{Support and reconstruction}\label{sec:detection}

\subsection{Detection on a single component}

If a spectral polynomial of degree~$r$ has a single distinct irreducible factor, the degree of that factor divides~$r$. A product of two different factors has no such constraint. For example two graphs with unequal multiplicities have normalization genus sum~$2g$, which can be much smaller than~$G_p$. The following observation lets us use the stronger divisibility from the single-component locus.

\begin{lemma}\label{prime:detect}
Let~$U\subset B$ be Zariski open. A rational linear combination of the functions~$a\mapsto\chi((\mathcal P_j)_a)$ which vanishes whenever the spectral curve in~$U$ has only one distinct irreducible component vanishes on all of~$U$.

More precisely, at a factorization into two monic factors of positive degree which are relatively prime over~$\C(C)$ there is a covector annihilating all infinitesimal variations of the product of the factors and pulling back to a nonzero covector at every point of the Hitchin fibre.
\end{lemma}
\begin{proof}
Work first on the full base with power sums~$p_j=\tr(\Phi^j)/j$, $1\le j\le r$. These are polynomial coordinates by Newton's identities. Write~$\det(v\id-\Phi)=A_1(v)A_2(v)$ with the two factors as in the statement. Monic factors over the function field have global coefficients of the indicated twists by integral closedness. Let~$\Pi(z)$ be the polynomial of degree less than~$r$ which is one modulo~$A_1$ and zero modulo~$A_2$. Its coefficient~$\Pi_j$ of~$z^{j-1}$ is meromorphic in~$L^{1-j}$. At each pole choose a local frame~$\omega$ of~$D_L=KL^{-1}$. The principal parts of~$\omega\Pi_j$ give classes~$\xi_j\in H^1(KL^{-j})$ and thus a cotangent vector~$\xi$ on the full base. In a direct sum of companion matrices a product variation satisfies
\begin{equation*}
 \sum_{j=1}^r\Pi_j\,\delta p_j=\tr(\Pi(\Phi)\delta\Phi)=\delta p_1(A_1)\,.
\end{equation*}
The last expression is regular. Multiplication by~$\omega$ and summation of residues show that~$\xi$ annihilates these variations.

For a stable pair~$(E,\Phi)$ in this fibre let~$\mathcal Z=\ker([\Phi,-]:\End E\to\End E\otimes L)$ be its centralizer. The pullback of~$\xi$ is represented by the principal parts of~$\omega\Pi(\Phi)$ in~$H^1(\mathcal Z D_L)$. In fact the tangent complex comes from changes of frame and of field, with differential~$[\Phi,-]:\End E\to\End E\otimes L$. Its Serre dual computes the cotangent space as degree-one hypercohomology of
\begin{equation*}
                 [\End E\otimes D_L\longrightarrow\End E\otimes K]
\end{equation*}
in degrees zero and one. The first cohomology of the kernel injects by the edge sequence. The dual of the differential of~$p_j$ multiplies by~$\Phi^{j-1}$, proving the assertion.

If the class were zero, there would be a meromorphic commuting endomorphism~$\Theta$ valued in~$D_L$ with exactly those principal parts and no other poles. Locally at a pole put~$U_0=\Theta/\omega-\Pi(\Phi)$. This regular endomorphism preserves the two generic summands. Its eigenvalues are integral, and adding one on the first summand preserves integrality. Thus the characteristic coefficients of~$\Theta$ extend and vanish, since they have strictly negative degree. In particular~$\Theta$ is nilpotent. Since~$\Theta$ commutes with~$\Pi(\Phi)$, on the first summand~$(U_0+1)^r=0$ and on the second~$U_0^r=0$. A polynomial equal to one modulo~$(t+1)^r$ and zero modulo~$t^r$ now takes~$U_0$ to~$\Pi(\Phi)$. The projector is therefore everywhere regular, contradicting stability since it splits the Higgs bundle into two nonzero summands. Scalar translation is among the product variations, so the cotangent calculation descends unchanged to the trace-free system.

Suppose the constructible function in the first assertion is nonzero. At a general point of a component of the closure of its nonzero locus it is locally a nonzero constant times the indicator of a smooth closed submanifold~$S$. We may arrange that~$T_aS$ lies in the image of the multiplication differential for a factorization as above. Indeed the finitely many types of coprime factorizations cover the reducible locus. On the inverse image of a dense open of~$S$, take a component dominating it and use generic smoothness. Choose a holomorphic function~$f$ with value zero and differential~$\xi$ at~$a$, adjusting its quadratic term so that~$f|_S$ is Morse there.

The composition~$f\circ h_L$ is submersive along the entire fibre. By proper base change for vanishing cycles and the decomposition theorem, every~$\mathcal P_j$ has zero vanishing-cycle stalk for~$f$ at~$a$. Thus the value of our function equals its integral over the local Milnor fibre~\cite[Propositions 4.11 and 4.19]{MaxSch}. On~$S$ the latter fibre has Euler number~$1+(-1)^{\dim S-1}$ if~$\dim S>0$, and zero otherwise. Neither equals one, a contradiction.
\end{proof}

\subsection{Multiplicity and normalization genus}

For a divisor~$M$ of~$r$ set~$\nu=r/M$. For~$a\in B$ write~$\mathsf F_a=\prod_i R_i^{n_i}$ with the~$R_i$ distinct monic irreducible factors over~$\C(C)$ in a rational frame of~$L$. Set~$B_M=\{a\in B\mid \gcd_i n_i\text{ divides }M\}$. This excludes precisely the powers~$\mathsf F_a=R^n$ for some~$n\mid r$ with~$n\nmid M$, so~$B_M$ is open. Indeed each power map on monic polynomials is finite onto its image. Its coordinates are weighted homogeneous of positive weights with common zero set the origin, so the quotient of the source coordinate ring by their ideal is finite-dimensional. Induction on the weight then gives module finiteness.

\begin{corollary}\label{prime:support}
Suppose~$\nu>1$. On~$B_M$ all coefficients of~$D_a$ below~$G_\nu=1+\nu u$ vanish. At~$G_\nu$ the only possible contributions are on~$M$ times an integral spectral curve with connected étale normalization of degree~$\nu$. In particular, on~$B\setminus\{0\}$ the analogous assertion holds for~$\nu=p$ and~$M=m$.
\end{corollary}
\begin{proof}
A single component of multiplicity~$n$ has reduced degree~$r/n\ge\nu$ on~$B_M$. By Riemann--Hurwitz its normalization has genus at least~$G_\nu$, with equality only for~$n=M$ and an étale cover. Use Proposition~\ref{comparison:div} and Lemma~\ref{prime:detect} for every lower coefficient, a linear combination of the stalk Euler functions by symmetry and bounded degree.

For the boundary remove the indicated loci as well. The set~$\mathcal E_\nu$ is finite by finite generation of the surface group. For each~$f:C'\to C$ the map on all trace-free sections of~$f^*L$ taking the characteristic polynomial to its~$M$th power is finite onto its image by the same homogeneity argument. A section generating a proper subextension of degree~$j<\nu$ gives a power of exponent~$M\nu/j>M$, excluded on~$B_M$. All remaining sections give integral images with normalization~$C'$, and conversely the spectral coordinate pulls back to such a section. The union of the images is closed in~$B_M$, so Lemma~\ref{prime:detect} applies on its complement.

On the entire punctured base every single component has reduced degree greater than one dividing~$r$, hence at least~$p$. The same proof applies, since a degree~$p$ section failing to generate the extension has trace zero only if it is zero.
\end{proof}

\begin{proposition}\label{prop:weighted}
At a spectral cycle~$\gamma=[Y_a]=\sum_{i=1}^{b_\gamma} m_i[Y_i]$ let~$g_i$ be the genera of the normalized components and~$M=\gcd_i m_i$. Throughout a neighbourhood of this point one has
\begin{equation*}
                 x^{\,b_\gamma+\sum_i(m_i/M)(g_i-1)}\mid D_z\,.
\end{equation*}
\end{proposition}
\begin{proof}
Consider first a nearby cycle with a single component of multiplicity~$n$. Map its normalization~$S$ to the central reduced curve by the retraction in Proposition~\ref{comparison:div}. The image of its fundamental class is~$\sum_i(m_i/n)[Y_i]$. Indeed the tube test in that proof counts~$m_i$ sheets with multiplicity, each counted~$n$ times on the nearby cycle. Thus~$n\mid M$.

Start with the disjoint union of the normalized components and add one vertex per singularity with an edge to each preimage. Collapsing these disjoint trees gives a homotopy equivalence to the reduced curve preserving the component classes. Lift the map up to homotopy to this model and approximate it by a piecewise linear map. Cut~$S$ along the inverse images of one interior point on each edge, chosen away from vertex images. These inverse images are disjoint unions of circles. Cap the cuts by discs mapping to the corresponding points. Each resulting surface maps, after retraction, to a normalized component or a point. The sum of the genera is at most~$g(S)$ and the signed degrees to the $i$th component add to~$m_i/n$.

By Kneser's inequality~\cite[Theorem~1]{Kneser}, a piece of nonzero degree~$t$ over the $i$th component has genus at least~$1+|t|(g_i-1)$, since~$g_i\ge g\ge2$ and geometric degree is at least~$|t|$. Each component receives at least one such piece. Summing gives~$g(S)\ge b_\gamma+\sum_i(m_i/n)(g_i-1)$, which suffices by Proposition~\ref{comparison:div}.

For each smaller coefficient the single-component points where it is nonzero form a constructible set, by constructibility of the stalks and the finite list of factorization types. Its complex and Zariski closures agree. The preceding estimate excludes the central point from this closure. Apply Lemma~\ref{prime:detect} on the complementary Zariski open and intersect the finitely many resulting opens.
\end{proof}

\subsection{Recovering all coefficients in prime degree}\label{sec:reconstruct}

\begin{proposition}\label{prop:reconstruct}
Fix the presentations of~$N$ and~$N_0$ in Section~\ref{sec:comparison}. Put~$Y_a^{[i]}=\operatorname{Hilb}^i(Y_a)$, the scheme of length~$i$ subschemes of~$Y_a$. For prime~$r$, the functions~$a\mapsto\chi(Y_a^{[i]})$ on~$\{a\in B\mid Y_a\text{ is integral}\}$ for~$0\le i\le d$ determine every~$F_\gamma$ and~$F_{r,N}$ by finite induction on strata, using Euler integrals on Milnor fibres and level sets. For composite~$r$ it suffices to supply in addition~$D_a$ on the punctured locus of powers of a single irreducible factor with exponent greater than one.
\end{proposition}
\begin{proof}
Over the integral locus the Hitchin system is a relative compactified Jacobian. Indeed spectral sheaves are rank-one torsion-free sheaves of fixed degree and are automatically stable. The total space is open in the smooth~$M^0$, and the curves are locally planar. Substituting~$y=-t$ with~$t$ formal, the formula of Migliorini--Shende~\cite[Corollary~2 and (4)]{MSh} gives
\begin{equation}\label{eq:reconstruction}
 (-1)^{b+d}t^d D_a(2-t-t^{-1})=(1-t)^2\sum_{i\ge0}\chi(Y_a^{[i]})t^i\,.
\end{equation}
Indeed the numerator term of degree~$j$ is~$(-1)^{b+j}\chi((\mathcal P_{j-d})_a)$, with the shift~$b$ from the base. The symmetric-power factors in degrees zero and two give the denominator. The left side~$R(t)$ satisfies~$R(t)=t^{2d}R(t^{-1})$ and has no negative powers, so coefficients through~$d$ suffice.

Off zero, the stated inputs now give every single-component value. For prime~$r$ a repeated irreducible factor alone would be a repeated graph, excluded by trace zero. Filter the closed nonintegral locus in the punctured base by successively removing smooth dense open strata from the current remainder, compatible with factorization type. Skip strata with given values. For each remaining stratum~$S$ arrange that~$T_aS$ lies in the image of a coprime multiplication differential at every~$a\in S$, by the generic smoothness argument of Lemma~\ref{prime:detect}. Shrinking the dense opens and continuing in smaller dimension gives a finite filtration.

Choose a function germ~$f$ vanishing on~$S$ with differential the covector of that lemma at~$a$. Local defining equations of~$S$ realize every conormal covector. As~$f\circ h_L$ is submersive over~$a$, the same vanishing-cycle argument gives
\begin{equation*}
 D_a=\int_{\overline{\mathbb B}_\epsilon(a)\cap\{f=\eta\}}D_z\,d\chi(z),
 \qquad 0<|\eta|\ll\epsilon\ll1\,.
\end{equation*}
The ball meets the current remainder only in the germ of~$S$, which the nonzero level avoids. This recovers the true constructible function at each step, independently of the choices. Both level sets in~\eqref{comparison:split} avoid zero. The split expression~\eqref{prime:hooks} thus gives the global polynomial. Use Theorem~\ref{thm:mobius} on multiple graphs and~\eqref{local:milnor} elsewhere.
\end{proof}
\section{Spectral curves with \'etale normalization}\label{sec:etale}

At the boundary in Corollary~\ref{prime:support}, the covering degree determines the genus and the multiplicity determines the rank on the normalization.

\begin{proposition}\label{etale:value}
Let~$f:C'\to C$ be a connected finite \'etale cover of degree~$\nu\ge2$, let~$M\ge1$ and put~$r=\nu M$, $G_\nu=g(C')=1+\nu u$. Take~$L$ of sufficiently large degree~$\ell$ and set~$k=\ell-u$. Let~$s\in H^0(C',f^*L)$ have trace zero and generate~$\C(C')$ over~$\C(C)$ after a rational trivialization of~$L$. Write~$\mathsf R_s(v)$ for its monic minimal polynomial. It is the characteristic polynomial of multiplication by~$s$ on~$f_*\OO_{C'}$, so its coefficients are global sections of the corresponding powers of~$L$. For the point~$a$ of the trace-free Hitchin base with polynomial~$\mathsf R_s(v)^M$,
\begin{equation}\label{etale:coefficient}
             [x^{G_\nu}]D_a=(-1)^{(\nu-1)k}\mu(M)M^{2G_\nu-3}\,.
\end{equation}
\end{proposition}

We realize the polynomial division in Proposition~\ref{comparison:div} by a compact torus quotient. Cyclic covers of large prime order separate the branches even at multiple contacts and compare this quotient with one for a nilpotent fibre on~$C'$.

\subsection{Sheaves on the spectral curve}

Let~$\pi_R:R\to C_0$ be a finite map to a smooth connected projective curve of genus~$g_0$, with each component mapping onto~$C_0$. Write~$\iota_i:D_i\to R$ for the normalizations of the reduced components. For a coherent sheaf~$\mathcal M$ write~$n_i(\mathcal M)$ for its length over the local ring at the generic point of component~$i$. Modulo classes of sheaves of finite support in the Grothendieck group of coherent sheaves,
\begin{equation}\label{etale:length}
 [\mathcal M]=\sum_i n_i(\mathcal M)[\iota_{i*}\OO_{D_i}]\,.
\end{equation}
Indeed filter by powers of the nilradical. On the reduced curve, passage to the normalizations modulo torsion changes the sheaves only at finitely many points. On each smooth component a rational basis identifies a vector bundle with a trivial bundle away from a finite set, with their difference in the group represented by point classes. The ranks summed over the filtration give the generic lengths. Thus for a line bundle~$B'$ on~$R$,
\begin{equation}\label{etale:twist}
 \chi(\mathcal M\otimes B')-\chi(\mathcal M)
      =\sum_i n_i(\mathcal M)\deg\iota_i^*B'\,.
\end{equation}

For pure one-dimensional~$\mathcal M$ the direct image~$(\pi_R)_*\mathcal M$ is locally free, since its torsion would be a submodule for~$(\pi_R)_*\OO_R$. Fix its rank~$R_0$ and degree one, so~$\chi(\mathcal M)=\chi_0=1-R_0(g_0-1)$ as in Section~\ref{sec:comparison}. Stability for the pullback of an ample line on~$C_0$ uses slope~$\chi(\mathcal M)/R_0$, since the leading Hilbert coefficient is proportional to rank. Coprimality excludes equal slope at smaller rank, and a proper subsheaf of equal rank has smaller Euler characteristic. Thus the moduli space is projective and admits \'etale local universal families by~\cite[Theorem 1.21(1)--(4)]{SimpsonI}. We use its reduced structure. Tensoring by degree-zero lines on every component preserves stability by~\eqref{etale:twist} applied also to subsheaves.

To obtain a universal family, let~$\mathcal U$ be a local family. Form the line
\[
 \det R\Gamma(\mathcal U)\otimes
 \big(\det((\pi_R)_*\mathcal U|_{z_0})\big)^{g_0-1}
\]
on its parameter space, with~$z_0\in C_0$ fixed. Here~$\det R\Gamma$ is the relative determinant of cohomology, with even degrees positive. The direct image in a flat family is locally free by fibrewise local freeness and base flatness. Determinants of cohomology can be formed locally using a two-term complex of vector bundles, by twisting on~$C_0$ by a sufficiently large effective divisor and restricting to that divisor. The resulting line has scalar weight~$\chi_0+(g_0-1)R_0=1$. Twisting the family by its inverse from the parameter space cancels the ambiguity of tensoring by a base line. Stable sheaves are simple. Indeed the endomorphism algebra is finite-dimensional, so a nonscalar endomorphism minus a suitable scalar would be nonzero and noninvertible. Its kernel and image would contradict the strict slope inequalities, since an injective endomorphism is surjective by equality of Hilbert polynomials. Consequently the normalized identifications on overlaps are independent of the scalar choices and satisfy descent.

Now take~$Y=Y_a$ with~$a\in B$ and~$Y_{\rm red}$ integral. Let~$\pi_Y:Y\to C$ be the projection and put~$X_Y=(h_L^{-1}(a))_{\rm red}$ in degree one. For this curve the moduli just described with~$C_0=C$, $R_0=r$ identifies with~$X_Y$. A module for the finite algebra of~$Y$ amounts to a bundle with a field acting by the fibre coordinate and satisfying the monic equation. The characteristic polynomial of such a field must be the prescribed power of the unique irreducible factor, by the rank. The converse follows by Cayley--Hamilton, and field-invariant subsheaves are precisely the submodules. These operations work in families on the reduced bases. In particular they identify the underlying compact spaces.

\subsection{A compact quotient of a Hitchin fibre}

For the curves~$R$ above write~$\mathcal J_R=\Pic^0(R)$ and~$\Jac(D_i)=\Pic^0(D_i)$. We use the Picard scheme of a projective scheme over a field~\cite[Corollary 4.18.3]{Kleiman}. There is an exact sequence
\begin{equation}\label{etale:pic}
 1\longrightarrow H_R\longrightarrow\mathcal J_R
       \xrightarrow{(\iota_i^*)_i}\prod_i\Jac(D_i)\longrightarrow 1
\end{equation}
with connected affine kernel. Indeed, on passing to the reduction, the logarithm identifies units congruent to one with the nilradical under addition. Its second cohomology vanishes, and the constants on each connected component of the reduction lift. This gives a vector group in the kernel. For the reduced curve, the quotient of the normalization units by the local units is supported at the singular points. It can be computed modulo the conductor, the largest common ideal of the curve and normalization rings. The groups of units in the resulting Artin algebras are products of multiplicative groups and vector groups, by residues and the logarithm. The units sequence gives surjectivity onto the full product of Picard groups, with kernel the quotient of these local unit groups by the images of the global units. This proves~\eqref{etale:pic}, including connectedness of the kernel. In particular multiplication by any positive integer is surjective on~$H_R$. Tensor product defines an algebraic action of~$\mathcal J_R$ on the sheaf moduli. This follows by descent from families of lines representing the Picard functor locally in the faithfully flat topology, since a line from the parameter space does not change the classifying map.

For~$Y$ as above let~$D$ be the normalization of its reduction, $G'=g(D)$ and~$A=\Jac(D)$. There is a continuous group section of~$\mathcal J_Y\to A$ in the complex topology. In fact these connected commutative Lie groups have universal covers given by their real Lie algebras under exponentiation. Connectedness of the kernel gives surjectivity on fundamental groups. Lift a basis of the exponential lattice of~$A$ to the lattice of~$\mathcal J_Y$ and extend real linearly to get a splitting, which exponentiates to the desired section. Denote its compact image by~$T$.

\begin{lemma}\label{etale:torus}
For such~$Y$ at a Hitchin point~$a$, any of these sections satisfies
\begin{equation}\label{etale:torusvalue}
       [x^{G'}]D_a=(-1)^{b+d+G'}\chi(X_Y/T)\,.
\end{equation}
Here~$T$ acts by tensor product and the right side uses rational sheaf cohomology of the compact quotient.
\end{lemma}
\begin{proof}
At a sheaf~$\mathcal M$ on~$Y$ let~$h$ be the rank on~$D$ of its pullback modulo torsion. Write~$[Y]=M[Y_{\rm red}]$. Then~$1\le h\le M$. Indeed the generic module has length~$M$ and has nonzero reduction by Nakayama's lemma. The determinant on~$D$ shows that the stabilizer in~$T$ lies in~$A[h]=\ker([h]:A\to A)$, where~$[h](a)=ha$ and we identify~$T$ with~$A$.

We construct classes on~$X_Y$ restricting to a basis of cohomology on every orbit. Choose a bundle~$V_0$ on~$C$ of rank~$r$ and degree~$-\chi_0$. Let~$\theta_X$ be the first Chern class of the determinant of cohomology of the universal family tensored with~$\pi_Y^*V_0$. The Euler characteristic on each fibre is
\begin{equation*}
               r\chi_0+r\deg V_0=0\,,
\end{equation*}
so this line is unaffected by tensoring the family by a line from the base.

Each orbit map~$o_{\mathcal M}:T\to X_Y$, $a\mapsto\mathcal M\otimes a$, pulls~$\theta_X$ back to the same nondegenerate alternating form on~$H_1(T,\Q)$. To see this, first use the orbit on~$\mathcal J_Y$. The equality~$H^0(Y,\OO_Y)=\C$ follows from~$(\pi_Y)_*\OO_Y=\bigoplus_{i=0}^{r-1}L^{-i}$. Thus we have a Poincar\'e line rigidified at a complex point of~$Y$ by~\cite[Theorem 2.5 and Answer 4.3]{Kleiman}. Tensor it with~$\mathcal M\otimes\pi_Y^*V_0$ to compute the orbit pullback. By additivity of the determinant and~\eqref{etale:length}, the only term contributing to the first Chern class is~$rM$ copies of the structure sheaf of~$D$ pushed forward to~$Y$. Indeed every point restriction of the Poincar\'e line has zero first Chern class, by connectedness of~$Y$ and rigidification. Its restriction over~$D$ is the pullback of the normalized Poincar\'e line~$\mathcal P_D$ on~$D\times A$, up to a base line with zero first Chern class.

Writing~$\pr_A:D\times A\to A$ for the projection, the resulting class on~$T\simeq A$ is
\begin{equation*}
             rM\,(\pr_A)_*\big(c_1(\mathcal P_D)^2/2\big)
\end{equation*}
by Grothendieck--Riemann--Roch~\cite[Theorem 15.2]{Fulton}. Only this term occurs since~$c_1(\mathcal P_D)$ is mixed of bidegree~$(1,1)$ in the two factors. Under the Abel map~$z\mapsto\OO_D(z-z_0)$ for fixed~$z_0\in D$ on the second factor, that mixed class pulls back to the mixed class of the diagonal of~$D\times D$, the tensor of the perfect cup pairing. Since the Abel map identifies first cohomologies, integration of the half-square gives the nondegenerate symplectic form up to sign. This argument uses the generic length~$M$, which can be larger than~$h$.

Let~$\beta:T\times X_Y\to X_Y$ be the action. Take slant products of~$\beta^*\theta_X$ with a basis of~$H_1(T,\Q)$ to obtain~$2G'$ classes of degree one on~$X_Y$. Pullback by~$\id\times o_{\mathcal M}$ changes the action to addition on~$T$ followed by the orbit map. The resulting slants on~$T$ are the contractions of the common alternating form, hence a basis in degree one. The map from~$T$ onto an orbit is the quotient by a finite group of translations, so it induces an isomorphism on rational cohomology by transfer. The exterior products of our classes therefore restrict to a basis on every orbit.

On~$X_Y$ and the orbits, singular cohomology agrees with sheaf cohomology by triangulability. The projection~$q_X:X_Y\to X_Y/T$ is a closed separated map of compact Hausdorff spaces. By adjunction the products give a morphism
\begin{equation*}
      \bigoplus_{j=0}^{2G'}\Q_{X_Y/T}[-j]^{\oplus\binom{2G'}j}
       \longrightarrow R(q_X)_*\Q_{X_Y}\,.
\end{equation*}
It is an isomorphism on stalks by topological proper base change~\cite[Tag 09V5]{Stacks}, since the fibres are precisely those compact orbits. Taking cohomology gives the factorization of~$B_a(t)$ as~$(1+t)^{2G'}$ times the Betti polynomial of the quotient. In particular the latter has finite coefficients and bounded degree. Proposition~\ref{comparison:div} now gives~\eqref{etale:torusvalue}. In rank one the statement follows directly from the Jacobian.
\end{proof}

\subsection{Algebraic strata for the quotient}

The section defining~$T$ is continuous and need not be algebraic. To count fixed points on the quotient, we use determinant maps on strata where the ranks on the normalized components are constant.

\begin{lemma}\label{etale:strata}
Consider the projective sheaf moduli on~$R$ above, with all~$D_i$ identified with a fixed smooth curve~$D$ of positive genus. Suppose the compact group~$T\simeq A=\Jac(D)$ acts through a continuous homomorphism to~$\mathcal J_R$ whose projection in~\eqref{etale:pic} is the diagonal. Fix the generic lengths~$n_i$ and denote the corresponding moduli space by~$\mathcal X$.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item The space~$\mathcal X$ is open and closed. The quotient~$\mathcal X/T$ admits a finite filtration with algebraic locally closed pieces on which~$H_R$ acts by tensor product. For any~$\Lambda\in H_R$ of prime order~$n$,
 \begin{equation}\label{etale:congruence}
          \chi(\mathcal X/T)\equiv\chi\big((\mathcal X/T)^\Lambda\big)\pmod n \,.
\end{equation}
 \item If at least two~$n_i$ are positive, then~$\chi(\mathcal X/T)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Line bundles of degree one on one normalized component and zero on the others lift to~$R$ by the units sequences. By~\eqref{etale:twist}, tensoring by such a line changes the Euler characteristic by~$n_i$. Both Euler characteristics are locally constant in flat families, which proves the first assertion.

Take a finite stratification by~$\mathcal J_R$-invariant locally closed pieces~$S$ on which the coherent pullbacks of the universal family to the~$D_i$ are flat over~$S$ with fixed Hilbert polynomials. Indeed on each reduced closed remainder, generic flatness gives a dense open where all pullbacks are flat. The maximal such open is open by properness of the curves and is invariant because tensoring by a fixed line preserves flatness. The polynomials are locally constant there and preserved by these degree-zero translations. Induction on the closed remainder gives the asserted filtration, which descends to the quotient.

On~$S$ let~$h_i=\rk(\iota_i^*\mathcal M)$ for~$[\mathcal M]\in S$. For~$n_i>0$ we have~$1\le h_i\le n_i$. The determinants of the full coherent pullbacks, including torsion, give morphisms~$\delta_i:S\to A$ after translating fixed degrees. They can be formed locally by presenting a flat family on the smooth curve as a quotient of a vector bundle. The kernel is flat over the base with locally free fibres, hence is locally free. Taking the determinant of the presentation shows that tensoring by a line restricting to~$a_i\in A$ adds~$h_i a_i$ to~$\delta_i$.

Choose~$i$ with~$n_i>0$ and put~$S_i=\delta_i^{-1}(0)$. We have a homeomorphism
\begin{equation}\label{etale:piece}
                    S/T\simeq S_i/A[h_i]\,.
\end{equation}
In fact translation into the determinant fibre amounts to solving~$h_i a=-\delta_i$ on~$A$. Local continuous solutions exist by the covering map~$[h_i]$, and their ambiguity is the finite group in~\eqref{etale:piece}. Each of its elements acts by tensoring by a fixed algebraic line bundle. Thus the right side is a finite quotient of a quasi-projective variety, and~$H_R$ acts algebraically there. The quotient Euler numbers can be computed additively on this filtration using cohomology with compact supports, since the whole quotient and its fixed subset are compact. On each algebraic piece the complement of the fixed set of~$\Lambda$ is a free cyclic cover of its quotient, of degree~$n$ if nonempty. Multiplicativity of the compactly supported Euler number for this cover gives~\eqref{etale:congruence}.

Now let~$j\ne i$ with~$n_j>0$. For any prime~$n'>\max_i n_i$ choose a point of order~$n'$ in the $j$th Jacobian, with zero coordinates on all others. It lifts to a line bundle of order~$n'$ on~$R$ by~\eqref{etale:pic}, since the $n'$th power of a lift can be cancelled using divisibility of~$H_R$. This line preserves~$S_i$ and acts freely on the right side of~\eqref{etale:piece}. Indeed any nonidentity power changes~$\delta_j$ by an element of exact order~$n'$, whereas the change under the finite diagonal ambiguity is killed by~$h_i<n'$. Each piece has Euler number divisible by every such prime and therefore zero. This proves (ii).
\end{proof}

\subsection{Separating the thickened branches}

Return to the data in Proposition~\ref{etale:value}. Put~$L'=f^*L$ and let~$Y$ be defined by~$\mathsf R_s(v)^M$. Its reduction is integral with normalization~$C'$ by the generating property of~$s$. In~$\Tot_{C'}(L')$ let~$Z$ be the $M$-fold thickening of the graph of~$s$, defined by~$(v-s)^M=0$. There is a finite morphism~$\iota:Z\to Y$ induced by~$f$. Translation by~$-s$ identifies~$Z$ with the $M$-fold zero section of~$L'$.

\begin{lemma}\label{etale:separate}
For every prime~$n>r$ there exists a line bundle~$\Lambda\in H_Y$ of order~$n$, trivial on~$Z$, such that the cyclic \'etale cover
\begin{equation*}
    \rho:Y_n=\Spec_Y\Big(\bigoplus_{j=0}^{n-1}\Lambda^{\otimes j}\Big)
                      \longrightarrow Y
\end{equation*}
has the following property. Its pullback to~$Z$ is a disjoint union of copies~$Z_i$ indexed cyclically by~$\Z/n\Z$, each mapping by a closed immersion into~$Y_n$. The reductions of these copies are all the irreducible components of~$(Y_n)_{\rm red}$.
\end{lemma}
\begin{proof}
Over a formal disc in~$C$ the cover~$f$ splits. The germs of the values of~$s$ on distinct sheets are distinct since the characteristic polynomial is separable of degree~$\nu$. At a collision of~$h\ge2$ of the values the completed map of algebras is
\begin{equation}\label{etale:rings}
 R_1=\frac{\C[[z]][v]}{\big(\prod_{j=1}^h(v-s_j(z))^M\big)}
   \longrightarrow
 R_2=\bigoplus_{j=1}^h\frac{\C[[z]][v]}{\big((v-s_j(z))^M\big)}\,.
\end{equation}
Here we retain only the sheets with this common value at~$z=0$. Monicity gives free modules of the same rank over~$\C[[z]]$ and the map is an isomorphism over~$\C((z))$. It is injective with finite-length cokernel. Away from collisions~$\iota$ is an isomorphism. A collision exists because the discriminant is a nonzero section of the positive-degree line~$L^{\nu(\nu-1)}$.

Choose a primitive $n$th root of unity~$\zeta$. At each collision assign distinct powers~$\zeta^{e_j}$ to the~$h$ branches. This is possible since~$h\le \nu<n$. The resulting unit of~$R_2$ modulo units of~$R_1$ gives a section of~$\iota_*\OO_Z^\times/\OO_Y^\times$ there. Indeed these unit quotients are computed modulo the common conductor of finite colength, so completion gives the same gluing data as the algebraic local rings. The connecting homomorphism to~$\Pic(Y)$ is injective on the global sections of this quotient since
\begin{equation*}
     H^0(Z,\OO_Z)=\bigoplus_{j=0}^{M-1}H^0(C',(L')^{-j})=\C \,.
\end{equation*}
All global units upstairs therefore come from downstairs. The class~$\Lambda$ obtained from the chosen units is trivial on~$Z$ and belongs to~$H_Y$ by~\eqref{etale:pic}. It is nontrivial, since a unit downstairs has equal residue on all branches. Its $n$th power is trivial with the trivialization induced by the unit data.

Using this trivialization in the algebra multiplication, the cover is locally obtained by extracting an $n$th root of a unit and so is finite \'etale. Over~$Z$ it splits with the stated cyclic labelling. Over the completed local ring of a collision it is also split, with one copy of~$R_1$ for each label. Choose the generator downstairs to restrict on branch~$j$ to~$\zeta^{e_j}$ times the chosen generator upstairs, replacing the gluing class by its inverse if necessary. Label a sheet by~$i$ when its generator evaluates to~$\zeta^i$. Then sheet~$i$ upstairs maps to sheet~$i+e_j$ downstairs on branch~$j$. Thus a given~$Z_i$ meets that lifted point in at most one branch. The projection from~$R_1$ to this branch in~\eqref{etale:rings} is surjective. Surjectivity on completed stalks proves the closed immersion for the finite map~$Z_i\to Y_n$. The copies exhaust the underlying curve and are disjoint over the generic point. This proves the last assertion.
\end{proof}

\subsection{Fixed sheaves and the nilpotent fibre}

We count fixed sheaves modulo~$n$. Lemma~\ref{etale:strata} removes all strata with more than one component, leaving just the nilpotent fibre after translation.

\begin{lemma}\label{etale:reduce}
Let~$X_Z$ denote the degree-one nilpotent Hitchin fibre of rank~$M$ and twist~$L'$ on~$C'$. Let~$T$ be a compact section for~$Y$ and let~$T'$ be its restriction to~$Z$. Then
\begin{equation}\label{etale:equality}
                        \chi(X_Y/T)=\chi(X_Z/T')\,.
\end{equation}
\end{lemma}
\begin{proof}
The restriction~$T'$ is a compact section over~$\Jac(C')$ since the map on the reduced normalization is the identity. For each prime~$n>r$ take~$\Lambda$ and~$\rho$ from Lemma~\ref{etale:separate}. On the compact quotient one has
\begin{equation*}
                      (X_Y/T)^\Lambda=X_Y^\Lambda/T \,.
\end{equation*}
Indeed, if~$\Lambda\otimes\mathcal M\simeq a'\otimes\mathcal M$ for~$a'\in T$, restriction to~$C'$ and the determinant imply~$(a')^h=1$ with~$1\le h\le M$, the rank used in Lemma~\ref{etale:torus}. Iterating the equality of the commuting actions shows that~$\Lambda^h$ fixes~$\mathcal M$. Since~$n$ is prime to~$h$, so does~$\Lambda$. The equality is a homeomorphism by compactness. Hence Lemma~\ref{etale:strata}(i) gives
\begin{equation}\label{etale:mod}
                   \chi(X_Y/T)\equiv\chi(X_Y^\Lambda/T)\pmod n \,.
\end{equation}

Let~$\mathcal M_n$ be the projective moduli of stable pure sheaves on~$Y_n$ with rank~$r$ over~$C$ and Euler characteristic~$1-ru$. With~$\Gamma=\Z/n\Z$ acting by deck translations~$i\mapsto i+1$ for its generator and by pullback on sheaves, pushforward gives a homeomorphism
\begin{equation}\label{etale:fixed}
                       \mathcal M_n/\Gamma \longrightarrow X_Y^\Lambda \,.
\end{equation}
We check stability first. Finite pushforward preserves purity, as can be seen by taking the direct image on~$C$, and preserves the rank over~$C$ and Euler characteristic. If a pushforward is stable, testing the images of subsheaves proves stability upstairs. Conversely for a stable sheaf~$\mathcal F$ upstairs,
\begin{equation*}
           \rho^*\rho_*\mathcal F\simeq
                         \bigoplus_{\sigma\in\Gamma}\sigma^*\mathcal F
\end{equation*}
is semistable, since the summands are stable of the same slope. A destabilizing subsheaf of the pushforward would pull back to one of this sum. Indeed pullback is faithfully flat, multiplying rank over~$C$ and Euler characteristic by~$n$, by the projection formula and~\eqref{etale:twist} for the powers of~$\Lambda$. Coprimality excludes strict semistability downstairs.

By the projection formula the pushforward is fixed by~$\Lambda$. Conversely a fixed stable sheaf~$\mathcal M$ has an isomorphism~$\Lambda\otimes\mathcal M\to\mathcal M$. Its $n$-fold iterate is a nonzero scalar under the given trivialization, by simplicity. Rescale the isomorphism so this scalar is one. This is exactly a module structure over the cover algebra, hence gives a sheaf upstairs, pure by its direct image on~$C$. The normalized choices form one deck orbit, since any two isomorphisms differ by a scalar. This proves bijectivity in~\eqref{etale:fixed}. The map is continuous since finite pushforward works in flat families, and the source is compact and the target Hausdorff. It intertwines the action of~$T$ downstairs with that of~$\rho^*T$ upstairs.

On the components~$Z_i$ let~$m_i$ be the generic lengths of an upstairs sheaf. They satisfy~$\sum_i m_i=M$ since each reduced component has degree~$\nu$ over~$C$. These vectors specify open and closed subsets by Lemma~\ref{etale:strata}. The cyclic shifts have free orbits on the vectors, since a nonidentity shift fixing one would make the vector constant and~$0<M<n$. Thus in taking the quotient by~$\Gamma$ we use one representative per orbit of vectors. The remaining compact action restricts diagonally on the copies of~$C'$. Whenever at least two entries are positive, Lemma~\ref{etale:strata}(ii) gives Euler number zero after this quotient by~$\rho^*T$.

The vectors with just one positive entry form a single orbit. A sheaf in the chosen piece is annihilated by the ideal of~$Z_i$ for the unique index~$i$ with~$m_i>0$. Indeed this ideal vanishes at the generic point of that thick component, so its image in the sheaf has finite support and must vanish by purity. Stability agrees with stability on~$Z_i$. Its rank over~$C'$ is~$M$, and~$1-ru=1-M(G_\nu-1)$ gives degree one on~$C'$. Slopes measured over~$C$ differ by a common factor from those over~$C'$. Translation by~$-s$ now gives the nilpotent fibre~$X_Z$. This identifies the compact spaces, since pushforward from the closed copy gives a continuous bijection onto the chosen piece. The action is that of~$T'$ under the same translation. There is consequently exactly one contribution~$\chi(X_Z/T')$ to the right side of~\eqref{etale:mod}. Both integers in that congruence are now independent of~$n$. Their equality follows as the primes are unbounded.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{etale:value}]
Take~$\ell$ large enough to apply Corollary~\ref{comparison:origin} also over~$C'$ with twist~$f^*L$. For fixed~$\nu$ this can be done simultaneously for all the covers, since the surface group is finitely generated and finite topological and finite \'etale covers agree~\cite[Exp.~XII, Th\'eor\`eme 5.1]{SGA1}. By Lemmas~\ref{etale:torus} and~\ref{etale:reduce}, the desired coefficient is~$(-1)^{b+d+G_\nu}\chi(X_Z/T')$. Over~$C'$ the twist has degree~$\nu\ell$, so the same torus formula and the origin coefficient give
\begin{equation*}
       \chi(X_Z/T')=(-1)^{(M^2-1)\nu\ell+2G_\nu}\mu(M)M^{2G_\nu-3}\,.
\end{equation*}
For~$M=1$ this quotient is a point. In all cases the sum of the two sign exponents satisfies
\begin{equation*}
 (r^2-1)\ell+g+G_\nu+(M^2-1)\nu\ell+2G_\nu
              \equiv (\nu-1)(\ell-u)\pmod 2\,.
\end{equation*}
This proves~\eqref{etale:coefficient}.
\end{proof}
\section{The boundary coefficient}\label{sec:prime}

The same quadratic form controls the local calculation over~$B_M$ and the global calculation on the punctured base for the least prime divisor~$p$.

\subsection{The quadratic form of a cover}\label{sec:local}

Take a divisor~$\nu>1$ of~$r$ and put~$M=r/\nu$. For~$[f:C'\to C]\in\mathcal E_\nu$ set~$c_f(N)=h^0(C,N\otimes V_f)$. Trace identifies
\[
 U_f=H^0(C,L\otimes V_f)=\ker\big(\tr_f:H^0(C',f^*L)\to H^0(C,L)\big).
\]
Define~$\rho_f:U_f\to B$ by~$\mathsf F_{\rho_f(t)}(v)=\det(v\id-m_t)^M$, where~$m_t$ is multiplication by~$t$ on~$f_*\OO_{C'}$ with values twisted by~$L$. Restrict this finite map to the inverse image of~$B_M$. By Corollary~\ref{prime:support} only generating sections remain. Normalization recovers the cover and section up to a deck transformation, and the stabilizer of a generating section is trivial. Hence Proposition~\ref{etale:value} gives on~$B_M$
\begin{equation}\label{prime:function}
 [x^{G_\nu}]D_a=(-1)^{(\nu-1)k}\mu(M)M^{2G_\nu-3}
 \sum_{[f]\in\mathcal E_\nu}\frac{((\rho_f)_*\one)(a)}{|\Aut_C(f)|}\,,
\end{equation}
where~$((\rho_f)_*\one)(a)=\#\rho_f^{-1}(a)$ counts distinct points. For~$\nu=p$ we can also use~\eqref{prime:function} on the entire punctured base by the last assertion of Corollary~\ref{prime:support}. On~$U_f$ the pullback of~$w$ is the quadratic form
\begin{equation}\label{prime:form}
 Q_f(t)=(w\circ\rho_f)(t)=\frac M2 e\big(\tr_f(t^2)\big),\qquad
 \rk Q_f=(\nu-1)k-c_f(N)\,.
\end{equation}
Indeed~$V_f$ is self-dual under the trace pairing and has degree zero. Riemann--Roch gives~$\dim U_f=(\nu-1)k$ for~$\ell$ sufficiently large. Tensoring~\eqref{comparison:extension} with~$V_f$ identifies the polar form up to a nonzero scalar with the connecting map~$U_f\to U_f^\vee$. Thus~$\operatorname{rad}Q_f=\{t\in U_f\mid dQ_f(t)=0\}$ is the image of~$H^0(C,N\otimes V_f)$.

\begin{proof}[Proof of Theorem~\ref{local:mobius}]
For the given~$\gamma$ choose a general surjection to~$L$ as in Section~\ref{sec:comparison}. At one general fibre we can separate the finitely many distinct points of its support, by global generation of~$N^\vee L$. Thus projection preserves the normalized components and their multiplicities. Subtracting the mean merely translates the image. The resulting point~$a$ belongs to~$B_M$. Proposition~\ref{prop:weighted} applies throughout a small ball, so the claimed power divides both terms of~\eqref{local:milnor}. Riemann--Hurwitz gives~$H_\gamma\ge G_\nu+b_\gamma-1$, with equality only if all components are étale after normalization. Thus only a single étale component can contribute at~$G_\nu$.

At~$G_\nu$ apply~\eqref{local:milnor} to~\eqref{prime:function}. Subtraction of the nearby Euler integral commutes with finite pushforward~\cite[Proposition 4.19(1)]{MaxSch}. On the restricted source this operation takes the constant function one to~$(-1)^{\rk Q_f}$ on the radical and zero elsewhere. Indeed the Milnor fibre is contractible at a regular point of the zero level. On the radical, removing the smooth directions gives a nondegenerate quadric of Euler number~$1-(-1)^{\rk Q_f}$, with empty fibre in rank zero.

Lifting~$t\in\rho_f^{-1}(a)\cap\operatorname{rad}Q_f$ to~$H^0(C,N\otimes V_f)$ and restoring the mean gives a map~$\widetilde t:C'\to X$ with image the integral component of~$\gamma$, since projection separates cycles. The projected section generates the extension, so~$C'$ is its normalization. Conversely the normalization map in the theorem yields such a lift after subtracting the mean. It is unique for each projected section since~$H^0(KL^{-1}\otimes V_f)=0$ for~$\ell$ large. The size of the deck orbit cancels the denominator in~\eqref{prime:function}. By the trace splitting~$f_*\OO_{C'}=\OO_C\oplus V_f$ the total sign exponent is
\begin{equation*}
 c+(\nu-1)k+\rk Q_f\equiv c+c_f(N)=h^0(C',f^*N)\pmod 2\,.
\end{equation*}
This proves~\eqref{local:cover}.
\end{proof}

\subsection{The global coefficient}

\begin{proof}[Proof of the congruence in Theorem~\ref{thm:prime}]
Set~$\nu=p$ and~$M=m$. By Corollary~\ref{prime:support}, the two level integrals in~\eqref{comparison:split} vanish below~$G_p$. To integrate~\eqref{prime:function} over~$w=1$ we use~$\chi(Q_f^{-1}(1))=1-(-1)^{\rk Q_f}$. This follows by splitting off the affine radical and retracting the smooth quadric to a sphere, and also holds in rank zero. Thus the summand for~$f$ in~$[x^{G_p}]J_e$, apart from~$\mu(m)m^{2G_p-3}/|\Aut_C(f)|$, is
\begin{equation*}
             (-1)^{(p-1)k}-(-1)^{c_f(N)}\,.
\end{equation*}
For~$N_0$ we have~$c_f(N_0)=(p-1)u$ by connectedness, duality and Riemann--Roch. Subtraction yields
\begin{equation}\label{prime:change}
 [x^{G_p}](J_{e_0}-J_e)
 =\mu(m)m^{2G_p-3}\big(A_p(C,N)-(-1)^{(p-1)u}A_p(C)\big)\,.
\end{equation}
By~\eqref{eq:split-range}, the term involving~$A_p(C)$ cancels in~\eqref{comparison:split}, proving~\eqref{intro:prime}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:shape}]
The roots of~$P_r$ with multiplicity are read off from~$q^r=1$. In fact
\begin{equation*}
 P_r(x)=x\prod_{j=1}^{r-1}\big(4\sin^2(\pi j/r)-x\big).
\end{equation*}
Inverse pairs give double roots, while~$q=\pm1$ give simple roots in~$x$ when present. The leading coefficient follows from~$q\to\infty$. After removing~$r^2x$, all factors have the form~$1-\lambda x$ with~$\lambda>0$. For square-free~$r$, formula~\eqref{intro:prime} thus gives alternating nonzero terms in the stated range. In fact~$|n_{g+j}|=r^{2g-3}e_j$ for~$0\le j<G_p-g$, where~$e_j=[t^j]\prod_{\lambda}(1+\lambda t)^u$ with multiplicities. Regard the~$u(r-1)$ parameters as independent before specialization. In~$e_j^2-e_{j-1}e_{j+1}$ a monomial with~$2a$ variables of exponent one and~$j-a$ of exponent two has coefficient~$\binom{2a}{a}-\binom{2a}{a+1}>0$. This gives strict log-concavity. The coefficient of~$x^2$ in~$P_r$ is~$-r^2(r^2-1)/12$, by expanding~$2-2\cos(r\theta)$ in~$x=2-2\cos\theta$.

A connected étale cover of prime degree~$p$ has trivial deck group unless cyclic, by freeness on fibres. With~$\mathbf F_p=\Z/p\Z$, cyclic covers correspond to lines in~$H^1(C,\mathbf F_p)$ and number~$(p^{2g}-1)/(p-1)$. For odd~$p$ their nontrivial character lines occur in inverse pairs. The equality~$h^0(N\alpha)=h^0(N\alpha^{-1})$ for a degree-zero line~$\alpha$ follows by Riemann--Roch and Serre duality, as~$N^\vee K\simeq N$. Every cyclic sign is therefore positive for odd~$p$, and both signs agree modulo two. This proves
\begin{equation*}
                   pA_p(C,N)\in 1+p\Z\,.
\end{equation*}
If~$\mu(r)=0$ and~$\mu(m)\ne0$, then~$p$ divides~$m$ exactly once. The second term in~\eqref{intro:prime} is the only one present. Since~$pA_p(C,N)$ is prime to~$p$, the exponent is~$(2G_p-3)-1$. If~$\mu(m)=0$, both terms vanish.
\end{proof}
\subsection{Vanishing for small prime covers}

The moduli space of stable bundles of rank two and determinant~$K$ is irreducible of dimension~$3u$. To recall the parameter argument, fix~$L$ as in~\eqref{comparison:extension}, uniformly for semistable bundles by Serre duality and the slope bound applied to~$NKL^{-1}(z)$ at each~$z\in C$. The semistable locus in the extension space maps onto the semistable moduli. Stable bundles exist, for instance by taking a general extension with subline~$A$ of degree~$u-1$ and quotient~$KA^{-1}$. A destabilizing line would split the extension after pullback along~$KA^{-1}(-D)\hookrightarrow KA^{-1}$ with~$D$ effective and~$\deg D\le1$. The kernels have dimension at most one and vary in at most one dimension, whereas~$h^1(A^2K^{-1})=g+1$. The dimension of the stable moduli follows from~$H^1(\End_0 N)$, where~$\End_0 N=\ker(\tr:\End N\to\OO_C)$, by Riemann--Roch, with no obstructions on a curve.

\begin{proposition}\label{prime:vanish}
For each fixed~$C$ there is a nonempty open of stable bundles~$N$ with determinant~$K$ such that~$H^0(N)=0$ and~$H^0(N\otimes V_f)=0$ for every connected étale cover of degree two, three or five.
\end{proposition}
\begin{proof}
First consider a fixed stable vector bundle~$V'$ of rank two or four with a nondegenerate symmetric pairing~$B':V'\otimes V'\to\OO_C$. Suppose that~$h^0(NV')$ is generically positive. On its constant-rank open, every section~$s$ lifts under every determinant-preserving first-order deformation of~$N$. Indeed one can work on a smooth chart with universal bundle and compute sections as the kernel of an evaluation map after a sufficiently positive twist. Constant rank gives base change. Differentiating the transition maps gives~$\eta s=0$ in~$H^1(NV')$ for each~$\eta\in H^1(\End_0 N)$. Write~$\wedge_N:N\otimes N\to\det N\simeq K$ for exterior multiplication. Serre duality, paired against~$s$ by the alternating form~$\wedge_N\otimes B'$, shows that
\begin{equation*}
      T\longmapsto (\wedge_N\otimes B')((T\otimes 1)s,s)
\end{equation*}
vanishes on traceless endomorphisms. In a local frame write~$s=e_1\otimes v_1+e_2\otimes v_2$. The two off-diagonal matrices and the diagonal difference give~$B'(v_2,v_2),-B'(v_1,v_1),2B'(v_1,v_2)$ times the determinant frame. Thus the image of~$N^\vee\to V'$ has isotropic saturation.

We bound the locus admitting such a map. Saturated isotropic subbundles~$S$ of fixed rank and degree are parameterized by the isotropy equations on an open of a Quot scheme. The tangent space consists of~$\dot S\in H^0(\Hom(S,V'/S))$ satisfying~$B'(\dot S v,w)+B'(v,\dot S w)=0$, by writing infinitesimal graphs.

\emph{Rank two image.} Here~$\rk V'=4$. Write~$\deg S=-\Delta<0$. Since~$V'/S=S^\vee$, the tangent dimension is~$h=h^0(\det S^\vee)\le \Delta$. We use the elementary bound that a positive-degree line on a curve of positive genus has at most its degree in sections, by successively removing points of an effective divisor. The determinant of~$N^\vee\subset S$ has a divisor in~$|K\det S|$ of length~$2g-2-\Delta$. For fixed divisor, successive elementary modifications require at most one parameter per point with repetitions, since the one-dimensional quotients of a two-dimensional fibre form a projective line. Every torsion quotient has such a filtration. On a stratum of constant~$\Delta,h$, Riemann--Roch therefore bounds the dimension by
\begin{equation*}
           h+(g-2-\Delta+h)+(2g-2-\Delta)\le3g-4\,.
\end{equation*}

\emph{Rank one image.} Let~$A\subset V'$ be the saturated line of degree~$-j<0$. Its isotropic tangent space is~$H^0(A^\vee U)$ for~$U=A^\perp/A$. We claim that its dimension is at most~$2j$. This holds for~$U=0$. Otherwise~$U$ is an orthogonal plane and its isotropic directions form an étale double cover. If the cover splits, then~$U=T\oplus T^\vee$ with~$\deg T=e\ge0$. The inverse image of~$T$ in~$A^\perp$ has degree~$-j+e<0$ by stability. Both~$j\pm e$ are positive and the line bound gives the claim. On a connected double cover~$\pi:C'\to C$, the tautological line~$T$ and its deck transform are complementary and paired perfectly. Thus~$\deg T=0$ and the two projections give~$U\simeq\pi_*T$. Apply the line bound to~$\pi^*A^\vee T$.

The saturation of~$A^\vee\to N$ is a line~$B_0=A^\vee(D)$ of degree~$\beta$ with~$j\le \beta\le g-2$ and~$D$ effective. It varies in dimension at most~$2j+\beta-j\le2\beta$. For fixed~$B_0$ the projectivized extension space has dimension~$h^1(B_0^2K^{-1})-1=3g-4-2\beta$. This gives the same bound~$3g-4$. In both cases only finitely many degrees occur, and the parameter spaces of flags and extensions have constructible images. They cannot cover an open of dimension~$3g-3$. This proves generic vanishing for~$V'$.

For a degree-zero line~$\alpha$, take~$N=J\oplus KJ^{-1}$ with~$J$ general of degree~$u$. Both summands of~$N\alpha$ avoid the effective locus in~$\Pic^u C$. Semicontinuity and density of stable points in the extension space give the claim, including~$\alpha=\OO_C$.

Finally, the trace-free permutation representation giving~$V_f$ is the orthogonal complement of the constants. Its irreducible summands give stable bundles, since on the Galois closure a subbundle of a trivial bundle has nonpositive degree and in degree zero its Grassmannian map is constant by the Plücker embedding. Descent would then give an invariant subspace. In degrees two and three the complement splits into lines or is an irreducible orthogonal plane. In degree five a doubly transitive group gives an irreducible complement since the permutation commutant has dimension two.

Otherwise label the five letters by~$\mathbf F_5$ so a five-cycle acts by translation. Each orbit on ordered pairs~$(a,b)$ of distinct letters is a union of classes of fixed difference~$b-a$. A smallest orbit involves one or two differences. A single difference forces the group to commute with a translation, hence to be cyclic. Opposite differences give a pentagon and its dihedral group. Any other pair gives a tournament. A vertex stabilizer preserves the two in-neighbours and the two out-neighbours and fixes each pair pointwise by the directed edge within it. The group is again cyclic. In the dihedral case reflection exchanges the characters within each of the two nontrivial inverse pairs, giving two irreducible orthogonal planes. Intersecting the finitely many opens completes Theorem~\ref{thm:prime}.
\end{proof}

\begin{example}\label{ex:twotorsion}
Let~$g=2$ and fix a nontrivial two-torsion line~$\alpha$. Take a general extension
\begin{equation*}
 0\longrightarrow\alpha\longrightarrow N\longrightarrow K\alpha\longrightarrow0,
 \qquad e\in H^0(K^2)^\vee\,.
\end{equation*}
If~$N$ is not stable, a line subbundle of degree at least one forces splitting over~$K\alpha(-D)$ for some effective~$D$ of degree at most one. As above, these kernels sweep out at most two dimensions in the three-dimensional extension space.

For each~$\beta\in\Pic^0(C)[2]$ the connecting form on~$H^0(K\alpha\beta)$ is~$(s,t)\mapsto e(st)$. If~$\beta\ne\alpha$, this space has dimension one and the square of a generator is nonzero. For~$\beta=\alpha$ a basis~$s,t$ of~$H^0(K)$ gives independent products~$s^2,st,t^2$ since~$s/t$ is nonconstant. Hence the sixteen forms are simultaneously nondegenerate for general~$e$. It follows that~$h^0(N\beta)=h^0(\alpha\beta)$, equal to one for~$\beta=\alpha$ and zero otherwise. In particular~$c=0$, but exactly one double cover has negative sign. Thus~$A_2(C,N)=(14-1)/2$, and Theorem~\ref{thm:prime} gives~$n_{3,4[C]}(X)=-8\cdot13/2=-52$.

For the cover~$f$ corresponding to~$\alpha$, the deck involution acts by~$-1$ on the line~$H^0(C',f^*N)$. Each nonzero section~$t$ of this space defines a map~$t:C'\to X$ over~$C$ that separates the two generic sheets. Theorem~\ref{local:mobius} gives~$n^{\rm loc}_{3,2[t(C')]}=8$. The family~$\C^\times/\{\pm1\}$ of such cycles has Euler number zero.
\end{example}
\section{An upper bound from subline degrees}\label{sec:upper}

The first coefficients depend on the genera of covers. To bound the other end, we choose a quotient of controlled degree and exclude low perverse degrees by varying a spectral equation through a finite subscheme.

\subsection{A quotient of prescribed degree}

Write~$\alpha=\alpha(N)$ for the maximum degree of a line subbundle of~$N$. The degrees are bounded above by embedding~$N$ into a sum of sufficiently positive line bundles. Also~$\alpha\ge0$. Indeed Riemann--Roch gives two independent sections of~$N(z)$ for a point~$z\in C$. Their wedge in~$K(2z)$ vanishes at some point~$w$ or is identically zero. A nonzero linear combination vanishes at~$w$, giving a subline of degree at least zero after saturation.

Choose~$L$ of degree~$\ell=2g+\alpha$. For every point~$z$ the vanishing
\begin{equation*}
 H^1(N^\vee L(-z))^\vee=H^0(NKL^{-1}(z))=0
\end{equation*}
follows from~$\ell-2u-1>\alpha$. Thus~$N^\vee L$ is generated and we obtain~\eqref{comparison:extension}. We explain why the critical chart works with this choice even though Section~\ref{sec:comparison} allowed an arbitrarily large twist.

An~$N$-valued Higgs field~$\theta:E\to E\otimes N$ with~$\theta\wedge\theta=0$ projects to an~$L$-valued field~$\Phi$. If the projected Higgs bundle is unstable, let~$E_1$ be its first Harder--Narasimhan term. Local splittings of~$N\to L$ give a second field commuting with~$\Phi$ by the spectral correspondence~\cite[Lemma 2.12]{KK}. The induced maps~$E_1\to(E/E_1)\otimes KL^{-1}$ glue, since changing the splitting adds a multiple of~$\Phi$. This Higgs morphism is zero by the slope inequality and~$\deg(KL^{-1})<0$. Thus~$E_1$ destabilizes the original pair. Conversely a subobject for the original field is invariant under~$\Phi$. Since rank and degree are coprime, stability is equivalent on the two sides.

The projection on power sums is finite on the Chow image. Indeed its weighted homogeneous coordinates have only the multiple zero section~$r[C]$ over the origin, since a finite cover has no nonzero section of the negative kernel. The finiteness argument of Corollary~\ref{prime:support} applies to this closed cone~\cite[Remark 2.15 and (3.9)]{KK}. It also separates cycles. After a common finite cover splitting their generic sheets, any two projected sheets that agree differ upstairs by a section of the negative kernel, hence agree before projection.

Use the full base~$\mathcal B=V\times B$ from Section~\ref{sec:comparison}. In coordinates~$(\sigma,a)$ the full equation is
\[
 P(v)=\mathsf F_a(v-\sigma)=v^r+\sum_{i=1}^r\widehat a_i v^{r-i},\qquad
 \widehat a_1=-r\sigma,\quad \widehat a_2=a_2+\binom r2\sigma^2.
\]
Thus~$\widehat a_i\in H^0(L^i)$ are independent coordinates on~$\mathcal B$. By~\cite[Theorem 3.2]{KK}, which requires~$\ell>2u$, the potential on this base is
\[
 W:\mathcal B\to\C,\qquad
 W=e(\widehat a_1^2/2-\widehat a_2)=\tfrac r2 e(\sigma^2)+w(a).
\]
For~$j\in\Z$ the full perverse cohomology sheaf is
\[
 \mathcal P_j^{\rm full}
 =\pH^j R(\id_V\times h_L)_*\Q_{V\times M^0}[b+k+d]
 \simeq \Q_V[k]\boxtimes\mathcal P_j.
\]
The stability check permits restriction to the stable open as in~\cite[Proposition 3.6]{KK}. The determinant calculation of~\cite[(3.6)--(3.8)]{KK} applies since~$L$ is generated. As in~\eqref{local:milnor}, proper pushforward and perverse exactness identify the finite pushforward of~$\pH^jR\pi_*\varphi_r$ with~$\phi_W[-1]\mathcal P_j^{\rm full}$, extended by zero from~$W^{-1}(0)$. Thus to eliminate a perverse index at every cycle it suffices to show that this complex vanishes.

\subsection{Varying the spectral equation}

\begin{lemma}\label{lem:incidence}
For each integer~$0\le n<2g(r-1)$ put~$\mathcal I_n=\{(P,Z)\in\mathcal B\times\operatorname{Hilb}^n(\Tot_C(L))\mid P|_Z=0\}$ with its zero-scheme structure. Then~$\mathcal I_n$ is smooth of dimension~$b+k+n$, and~$W$ pulled back to~$\mathcal I_n$ is a submersion.
\end{lemma}
\begin{proof}
The ambient product of~$\mathcal B$ and the Hilbert scheme of the smooth surface is smooth of dimension~$b+k+2n$ by~\cite[Theorem 2.4]{Fogarty}, applied on a smooth projective completion and then restricted to the open surface. The equation is a section of the rank~$n$ bundle with fibre~$H^0(Z,L^r)$, suppressing pullback from~$C$. Vertical displacements in~$H^0(Z,L)$ give Hilbert tangent vectors by restricting the corresponding derivations to the ideal of~$Z$. Their image under the linearized equation is~$P_v H^0(Z,L)$, where~$P_v=\partial P/\partial v$. Thus we need only span~$H^0(Q\otimes L^r)$ for
\begin{equation*}
          Q=\operatorname{coker}\big(L^{1-r}|_Z
                    \xrightarrow{P_v}\OO_Z\big).
\end{equation*}

Filter the direct image of~$Q$ to~$C$ by the images of~$\bigoplus_{j=0}^i L^{-j}$ acting on~$1$ by~$1,v,\ldots,v^i$ in a local frame. Since~$P_v$ has leading term~$rv^{r-1}$, the filtration ends at~$i=r-2$. Its successive quotients are~$L^{-i}|_{D_i}$ for effective divisors~$D_i$, possibly empty. Multiplication by~$v$ surjects from each quotient tensored by~$L^{-1}$ onto the next. Thus~$d_i=\deg D_i$ decreases weakly and~$(i+1)d_i\le n$. For~$0\le i\le r-2$ we have
\begin{equation*}
  n<2g(r-1)\le r\ell-2u\le(i+1)((r-i)\ell-2u),
\end{equation*}
where the last difference is~$i((r-i-1)\ell-2u)$. Consequently~$H^0(L^{r-i})\to H^0(L^{r-i}|_{D_i})$ is onto. Varying~$\widehat a_{r-i}$ in descending order of~$i$ spans the quotient, proving smoothness.

Now~$d_{r-2}<2g=\ell-\alpha$. There exists~$\delta\widehat a_2\in H^0(L^2(-D_{r-2}))$ with~$e(\delta\widehat a_2)\ne0$. Otherwise Serre duality would make the extension split after pullback to~$L(-D_{r-2})$, giving a subline after saturation of degree greater than~$\alpha$. This variation has zero top graded component. Cancel its lower components using~$\delta\widehat a_3,\ldots,\delta\widehat a_r$ and then a vertical displacement. With~$\delta\widehat a_1=0$ the resulting tangent vector has~$dW=-e(\delta\widehat a_2)\ne0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
The projection~$\mathcal I_n\to\mathcal B$, $(P,Z)\mapsto P$, is projective, since the spectral family is finite over~$C\times\mathcal B$. On the smooth spectral locus its fibre is a symmetric power. For~$n<2g(r-1)<d$ its degree~$n$ cohomology contains~$\wedge^n\mathcal H$ as a direct summand of local systems~\cite[(1)]{MSh}, with~$\mathcal H$ pulled back from the trace-free base. By the decomposition theorem its intermediate extension is a summand of the zeroth perverse direct image of~$\Q_{\mathcal I_n}[b+k+n]$. By the support theorem used in Proposition~\ref{comparison:div}, that extension is~$\mathcal P_{n-d}^{\rm full}$. Lemma~\ref{lem:incidence} and proper base change kill its vanishing cycles. Relative hard Lefschetz kills the opposite index as well. The largest exponent of~$y$ is therefore at most~$d-2g(r-1)$. Since~$x^h$ has highest Laurent term~$y^h$, substituting~$\ell=2g+\alpha$ gives~\eqref{eq:upper}.

Finally suppose~$N=A\oplus KA^{-1}$ and~$\ell_A=\deg A>2u$. Apply the stability argument to the projection onto~$A$. The remaining field is a Higgs morphism to the negative twist, hence zero, also in families by relative Hom vanishing. Thus the moduli space is the smooth full~$A$-twisted Higgs space. Its canonical line is trivial by the determinant argument above even if~$A$ has base points. Indeed a nonzero section exists by Riemann--Roch, and filtering its zero divisor by points with repetitions leaves only determinants of~$\End(E_z)$ and fixed lines in the ratio of determinants. The former are canonically trivial. The canonical line therefore gives a Calabi--Yau orientation for the zero critical chart. Its vanishing-cycle sheaf is~$\Q[b_A+d_A]$ by~\cite[Theorem 2.3 and Lemma A.5]{MT}. All compact cycles lie in~$\Tot_C(A)$ by negativity. We may thus compute on the full spectral base of~$A$. At the highest perverse index~$d_A$ the support theorem gives the shifted constant sheaf on the full base, since the top exterior power of the symplectic local system is trivial. The base is the affine space~$\bigoplus_{i=1}^r H^0(A^i)$ of dimension~$b_A$, so the stalk and global Euler numbers both equal~$(-1)^{b_A}$. This proves~\eqref{eq:positive}.
\end{proof}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\pdfbookmark[1]{References}{references}

\end{document}